\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx}
\newcommand{\profiles}{\includegraphics[width=.95\linewidth]{profiles.pdf}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathcal R}
\newcommand{\gd}{g_{\dagger}}
\newcommand{\dd}{\delta_{\times}}
\newcommand{\ds}{\delta_*}

\newcommand{\half}{\tfrac12}
\begin{document}
\begin{center}
{\LARGE\bfseries Coexistence and coalescence of maximizers\\[4pt] under a moving endpoint\par}
\vspace{9pt}
{\large Atsuo Sadahiro}\\[4pt]
{\small 2 January 2027}
\end{center}
\begin{abstract}
When can one rounded component approximate the optimal dual multiplier of two nearby components equally well in two different ways? We reduce the uniform approximation problem to a scalar maximization in which an interior stationary point competes with a moving endpoint. As the admissible interval shrinks, the equal-value transition at the origin lies asymptotically one third of the way between two stationary degeneracies in the load-independent parameter $2a^3$. We classify the first correction and prove strict monotonicity of the normalized second correction where the first correction vanishes. At large sensitivity $r$, the thresholds for loss of a crossing and loss of an interior minimum differ from exact doubling by a positive term of order $r^{-5}$.

For fixed sensitivities and a nondegenerate tie with strict auxiliary constraints, we prove local uniqueness of the coexistence load at small component separation $s$. At a specified tie we determine when each mixed background perturbation first enters its expansion in $s^{1/3}$. A variation first visible in derivative order $m\ge4$ contributes weight $m-3$. Every nonconstant monomial of total weight $P$ has nonzero coefficients at orders $2+2P$ and $3+2P$, and vanishes below order $2+2P$.
\end{abstract}

\section{Problem and main results}
When a maximizer changes branches, the parameters for which two distinct global maximizers tie form an equal-value set. This is related to the Maxwell set of a family of functions after sign reversal \cite[Sec.~3]{sk}. Here a boundary point is one of the competitors. Its motion matters twice. It determines the tie, and it can exclude the crossing of a reference value even while an interior minimum remains.

Fix real sensitivities $2\le r<g\le G$ and put $T=1/G$. A displacement $k$ at tolerance $d>0$ is constrained by $G|k|\le d$. Write $t=k/d$, $a>0$, and
\[
 f(t)=((1+t)^2(1+rt))^{1/3},\quad w_t=1-d(1+t),\quad X=d(1-t).
\]
We work where $w_t>0$. For a load $Q\ge0$, a width variable $B$ must satisfy
\begin{equation}\label{eq:width}
 \max\{a^3,w_t^2[a^3+Q-d+gdt]_+\}\le B\le\min\{L,R,V\},
\end{equation}
where $[s]_+=\max(s,0)$ and
\[
\begin{aligned}
 L&=(a+df)^3,\qquad I(l,b)=(l+X)^2(a^3/l^2+b),\\
 R&=\inf_{l\ge1}I(l,d(1+gt)),\quad
 V=\inf_{0<l\le1}I(l,d(1+gt)+Q).
\end{aligned}
\]
We maximize $Q$ over $t\in[-T,T]$ and $B$. The feasibility of a proposed load can be tested by comparing each lower bound with each upper bound. The comparison with $L$ gives the scalar objective. Section 3 proves that the other two bounds allow its maximizing fits in the regime studied here.

\newpage
\subsection*{How the two limits are related}
The coefficient problem describes the leading error when the separation $s$ between two components tends to zero. The endpoint $T$ measures how far a fitted center can move relative to the allowed error. There are two ways to continue the analysis from the same limiting tie.

\paragraph{Moving the endpoint.}
Sections 2--8 take the coefficient problem as given and vary $T$. Theorems~\ref{finite} and~\ref{infinite} describe the position of the transition and its behavior at large sensitivity. The ratio $1/3$ comes from integrating a stationary equation twice. The feasibility comparisons and the signs of the higher corrections depend on the particular model. Section 9 describes the exact algebra and the numerical examples.

\paragraph{Resolving the two fits.}
Appendices A and B derive the coefficient problem from two linear constraints on Euclidean blocks. At a distinct tie the two limiting fits have the same leading error $sd$. For fixed sensitivities, Appendices C--E show how the order-$s^{4/3}$ error correction selects a fit and how to adjust the load to restore coexistence. Theorem~\ref{unique} controls secants of both optimized errors. This proves uniqueness of the nearby crossing even when the active controls change.

\paragraph{What the background reveals.}
Appendices F--J give explicit error bounds for one background with $r=4$ and $g=G=8$. Appendices K--O retain this limiting tie and vary the background. Theorem~\ref{fourth} gives backgrounds with the same first three load corrections and opposite fourth corrections. Theorems~\ref{law} and~\ref{weights} (pp.~\pageref{law} and~\pageref{weights}) describe the dependence at all orders. For example, an interaction of changes in derivatives four and five first appears at order eight in $s^{1/3}$, just as a linear change in derivative six does. The order alone cannot distinguish those sources.

\paragraph{Scope and notation.}
The small-$T$ results do not require error estimates uniform in $s$. Conversely, the small-$s$ results hold with the sensitivity triple fixed. We make no joint-limit assertion. The control ratio $X$ in Appendix A is a physical coordinate, whereas $X=d(1-t)$ in the coefficient problem is a scaled distance. The load $Q$ at a limiting tie is distinct from the perturbed coexistence load $q_c(s)$. The scalar function $q$ in Section 3 bounds $Q/d$. In the higher-order expansions, $w=s^{1/3}$ is distinct from the width factor $w_t$ in \eqref{eq:width}.

\newpage
\section{Three levels and two scales}
Put $P=2a^3$. For small $T$, consider the stationary branch passing through $t=0$ as $d$ varies. We use three values of $P$.
\begin{itemize}
\item $P_0$ is the level where the stationary equation has a double root at zero.
\item $P_c$ is the level where zero is stationary and ties the endpoint $T$ for the maximum.
\item $P_E$ is the level where the stationary maximizer and the competing endpoint coalesce at $T$.
\end{itemize}
The tolerance $d$ is chosen separately at each level. Section~3 constructs these levels and the intervening ties. Define
\[
 \R=\frac{P_c-P_0}{P_E-P_0},\qquad z^2(r+2+2z)=g,\quad z>0 .
\]
The results concern this branch. Throughout, a crossing means a finite solution of $\R=1/3$.

\begin{theorem}\label{finite}
For fixed $r,g$ and small $T>0$, the levels satisfy $P_0<P_c<P_E$ and
\[
 \R=\tfrac13+\lambda(r,z)T+\mu(r,z)T^2+O(T^3).
\]
There is a threshold $r_0=3.7975767114\ldots$. For $r\le r_0$ the coefficient $\lambda$ is positive throughout $g>r$. For $r>r_0$ it changes from negative to positive at a unique $g=\gd(r)$, strictly increasing in $r$. On this curve $m=\mu/r^2$ increases strictly with range
\[
 (m_0,46/405),\qquad
 0.066618234396079857552<m_0<0.066618234396079857553 .
\]
\end{theorem}
In particular, at each finite point of the curve, approach from $\lambda<0$ produces a local minimum at $G_*$ and a crossing $\R=1/3$ at $G_\times$, with $G_*/G_\times\to2$. Indeed the positive small roots of $\R_T=0$ and $(\R-1/3)/T=0$ are $-\lambda/(2\mu)+O(\lambda^2)$ and $-\lambda/\mu+O(\lambda^2)$. The factor two follows from differentiation. The strict sign of $\mu$ along the whole curve is the model-dependent assertion.

\begin{theorem}\label{infinite}
Let $\delta=(\gd(r)-g)/r$, $U=r/g$, $v=g/G$. For $r\to\infty$ and bounded $\delta$, uniformly in $C^2[0,1]$ after extension at $v=0$,
\[
 F(v)=\frac{\R-1/3}{U^2}=\frac{46}{405}v^2-\frac7{135}\delta v+O(r^{-1}).
\]
The thresholds for a finite crossing and an interior minimum satisfy
\[
 \dd=\frac{46}{21}+\frac{368}{1029r}+O(r^{-2}),\qquad
 \ds-2\dd=\frac{98558613}{672280}r^{-5}+O(r^{-6}).
\]
For sufficiently large $r$ in this bounded-$\delta$ regime, the crossing exists exactly for $0<\delta\le\dd$, and the interior minimum exactly for $0<\delta<\ds$. Whenever both exist, $G_*/G_\times=2+O(r^{-5})$ uniformly.
\end{theorem}

\newpage
\section{Reduction to a stationary branch}
Eliminating $B$ amounts to adding each lower inequality to each upper inequality with dual multipliers $(1,1)$. Each upper bound is at least $a^3$ by inspection. The comparison with $L$ gives $Q/d\le q$, with
\[
 q=1-gt+\frac{(a+df)^3/w_t^2-a^3}{d},\qquad
 q_t=3f'y^2+2y^3-g,\qquad y=(a+df)/w_t .
\]
For now maximize $q$. Write $Y^2(3f'+2Y)=g$ for the positive root, so $Y(0)=z$, and set
\[
 D=f+(1+t)Y,\quad d_s(t,a)=(Y-a)/D,\quad
 d_f=Y'/D',\qquad E=Y-Dd_f .
\]
Since $f'>0$, $q_t$ has the sign of $d-d_s$. Also
\[
 (d_s)_t=\frac{D'}{D^2}(a-E),\qquad
 Y'=\frac{-f''Y}{2(f'+Y)}>0,\qquad
 -f''=\frac{2(r-1)^2 f}{9(1+t)^2(1+rt)^2}.
\]
At zero one obtains
\[
 h_0=\frac{z(r-1)^2}{(r+2+3z)^2},\quad a_0=E(0)=\frac{z-h_0}{1+h_0},
\,  E'(0)=\frac{z(r-1)^2(8r^2+15rz+17r+12z+2)}{(r^2+4r+9z+4)^2}.
\]
Thus $0<a_0<z$ and $E$ increases near zero. Take $T$ small, $a_0\le a\le E(T)<z$, $d_z=d_s(0,a)$, and $d_z\le d\le\max_{[0,T]}d_s$. Then $t<0$ is inferior to zero, since $d_s$ increases on the negative interval. All such $d$ approach $d_f(0)=h_0/(1+h_0)$ as $T$ shrinks.

\begin{lemma}\label{dual}
For this range the maximum load is $d\max q$ for sufficiently small $T$.
\end{lemma}
\begin{proof}
At a maximizing point $t\ge0$, use $Q/d=q(t)\ge q(0)\ge1$. The unrestricted infimum of $I(l,b)$ over $l>0$ is $(a+(X^2 b)^{1/3})^3$, by differentiation. The key difference is
\[
 (1-t)^2(1+gt)-f^3=t[g-r-4-2(g+r)t+(g-r)t^2].
\]
For $z>1$, $g>r+4$ and the difference is nonnegative at small $T$, so $R,V\ge L$. For $z\le1$ we have $a_0<1$. At $t=0,a=a_0,d=d_f(0)$ the unrestricted minimizer for $R$ is $l=a_0$, excluded by $l\ge1$. Hence $R>L$ persists by continuity. For $V$, adding $(1-t)^2 Q/d$ to the difference gives at least $(1-T)^2-8T>0$, using $gt\le1$ and $r<g$. Thus $L$ is feasible in \eqref{eq:width}.
\end{proof}

\newpage
\subsection{The tie and its endpoint}
At $d=d_z$, $d_s$ first increases then decreases, allowing either part to be empty. Thus $q$ can attain its maximum only at zero or $T$. At $a=a_0$ the right endpoint wins, while at $a=E(T)$ zero wins. Set $h=d_z/(1-d_z)=(z-a)/(1+a)$, $\eta=(f(T)-1)/T$, and define
\[
 N=3z^2(f'(0)-\eta)/T,\qquad J=3z\eta^2+2g-z^3,\qquad C=T(\eta^3-g).
\]
Direct expansion gives
\[
 q(T)-q(0)=T^2\frac{Ch^2+Jh-N}{(1-hT)^2}.
\]
Since $J(0)>0$, $C(0)=0$ and $h$ decreases with $a$, the sign changes exactly once at
\[
 h=\frac{2N}{J+\sqrt{J^2+4CN}},\qquad A(T)=\frac{z-h}{1+h}.
\]
The formula extends analytically to $T=0$ with $A(0)=a_0$.

For $A(T)<a<E(T)$, write $m=E^{-1}(a)$. As $d$ increases from $d_z$ to $d_s(m,a)$ the first root $n$ of $d_s=d$ moves from zero to $m$. The maximum is at $n$ or $T$. The difference $q(T)-q(n)$ starts negative and ends positive, since at the last tolerance $q_t$ is positive except at $m$. In the open interval its derivative in $d$ is
\[
 \int_n^T q_{td}(s)\,ds>0
\]
because $y_d=(f+(1+t)a)/w_t^2>0$. Hence exactly one tie occurs. As $a\uparrow E(T)$ the tying root tends to $T$. Indeed any limit below $T$ would leave $d_s$ strictly increasing from that root up to $T$, forcing $q(T)<q(n)$. At $a=E(T)$ the stationary root is double at $T$ because $(d_s)_{tt}=-D'E'/D^2<0$ there. The same calculation at zero gives the initial double root. This establishes
\[
 P_0=2a_0^3,\qquad P_c=2A(T)^3,\qquad P_E=2E(T)^3 .
\]

\subsection{Why the leading ratio is one third}
Locally $q_t$ is a positive analytic multiple of $d-d_s(t,a)$. At the tie $d=d_z$ this last difference equals
\[
 -\int_0^t\frac{D'(s)}{D(s)^2}\bigl(A(T)-E(s)\bigr)\,ds .
\]
Integrate once more to impose $q(T)=q(0)$. After division by a common positive constant the result is
\[
 0=-\tfrac12(A(T)-a_0)T^2+\tfrac16 E'(0)T^3+O(T^4).
\]
This proves $A'(0)=E'(0)/3$. The change of variable $a\mapsto 2a^3$ has nonzero derivative at $a_0$, so it preserves this leading ratio.

\newpage
\section{The critical curve}
Write $e_i=[T^i]E^3$ and $c_i=[T^i]A^3$. Series division gives
\[
 \lambda=\frac{c_2-e_2/3}{e_1}=\frac{P(r,z)}{Q_1(r,z)},\quad
 M=\frac{c_3-e_3/3}{e_1},\qquad \mu=M-\lambda e_2/e_1 .
\]
Here $P(r,z)$ denotes a polynomial, distinct from the level $P=2a^3$. With $X_0=r-2$ its coefficients of $X_0^iz^j$ are
\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$i\backslash j$&0&1&2&3&4\\\midrule
0&208576&657516&749448&369792&67068\\
1&291856&919899&971451&418149&61965\\
2&28164&278532&334728&129924&14580\\
3&$-163765$&$-161715$&$-39735$&$-945$&0\\
4&$-122020$&$-126432$&$-39672$&$-3780$&0\\
5&$-38526$&$-29700$&$-5310$&0&0\\
6&$-5816$&$-2400$&0&0&0\\
7&$-344$&0&0&0&0\\\bottomrule
\end{tabular}
\end{center}
The denominator is positive and equals
\[
 54(r+3z+2)(2r+3z+1)((r+2)^2+9z)(8r^2+15rz+17r+12z+2).
\]
The accompanying program obtains these expressions by cubing the series for $f$ through degree five and solving the equation for $Y$ through degree four. At each positive order the coefficient of the new unknown in the latter equation is $6z(f'(0)+z)$. This suffices for $E$ to degree three. For $h$ through degree three, the equation $Ch^2+Jh=N$ has diagonal coefficient $J(0)$.

Divide each of the first four column polynomials by $X_0^2$. Each decreases strictly for $X_0>0$ and crosses zero once. Substitution brackets the corresponding $r$ values in $(3,7/2),(7/2,4),(5,6),(9,10)$ respectively. The last column stays positive. In ascending powers of $z$ there is therefore at most one change of sign, from negative to positive. Any positive root is simple by Descartes' rule, with $P_z>0$. Also $P_r<0$ there by the same division applied at fixed $z$. Hence the positive root increases with $r$.

At the excluded edge $g=r$, we have $r=2z^2/(1-z)$ and $(\sqrt5-1)/2\le z<1$. Substitution gives
\[
 P=\frac{2(1+z)^9 b(z)}{(1-z)^7},\quad
 b(z)=64z^5+20z^4-335z^3+181z^2+47z-20.
\]
All coefficients of $(1+s)^4 b'((3+5s)/(5+5s))$ are negative. Since $b(0.7)>0>b(0.8)$, the unique edge root $z_0$ gives $r_0=2z_0^2/(1-z_0)$. Monotonicity of $g$ in $z$ now gives the sign classification in Theorem~\ref{finite}.

\newpage
\section{A certificate for the second coefficient}
Let $M=U_1/V_1$ in reduced form with $V_1$ positive, using the recurrence above. On $P=0$ we may differentiate $M/r^2$ along the curve because there $M=\mu$. Its derivative is $W/(r^3 V_1^2 P_z)$, where
\[
 W=(r(U_1)_rV_1-rU_1(V_1)_r-2U_1V_1)P_z
 -r((U_1)_zV_1-U_1(V_1)_z)P_r .
\]
To exclude common zeros of $P,W$, we use both projections. Up to nonzero constants the exact polynomial divisions in \texttt{critical.py} give
\[
\begin{aligned}
 \operatorname{Res}_z(P,W)&=(2r-11)^3(r+2)^{24}(r-1)^{116}(20r^2+5r+2)F_1(r),\\
 \operatorname{Res}_r(P,W)&=(2z+5)^3 z^{24}(z+1)^{116}F_2(z).
\end{aligned}
\]
Both residual factors are primitive of degree 23 with positive leading coefficient. The following two tests use all 24 coefficients in each row.
\begin{center}
\begin{tabular}{lll}
\toprule
Polynomial & Coefficients & Excluded range for common zeros\\\midrule
$(2+2s)^{23}F_1((7+11s)/(2+2s))$ & negative & $7/2<r<11/2$\\
$F_2(2+s)$ & positive & $z\ge2$\\\bottomrule
\end{tabular}
\end{center}
Since $P(11/2,2)=-903981141/8$, the increasing positive root is above 2 for all $r\ge11/2$. This covers even the zero of the explicit factor $2r-11$. Finally $P(4,1)=0$, $W(4,1)>0$ and $\mu(4,1)=3986/3645$. Continuity gives $m'>0$ along the entire curve.

At the lower end $m_0=U_1(r_0,z_0)/(r_0^2 V_1(r_0,z_0))$. The certificate bisects $[7/10,4/5]$ 110 times for $b$ and evaluates each signed monomial at the appropriate ends of the resulting positive box. The resulting enclosure is the one in Theorem~\ref{finite}.

For the other end put $z=wr^2$. The leading coefficient of $P$ in $r$ is $14580w^4-3780w^3$ at degree 10. Fixed positive values of $w$ on opposite sides of $7/27$ give opposite signs for all sufficiently large $r$. Uniqueness then gives $w\to7/27$. The leading coefficients of $U_1$ and $r^2V_1$ at degree 19 are respectively
\[
 -163683828w^8+81723816w^7-3478788w^6,\qquad
 430467210w^8+95659380w^7+5314410w^6 .
\]
Their quotient at $7/27$ is $46/405$. This proves Theorem~\ref{finite}.

\paragraph{Role of computation.}
The sign tests are exact integer or rational calculations. The files record the coefficients after transformation. Floating-point root plots would not exclude a common zero on the unbounded branch.

\newpage
\section{A regular chart at infinity}
Set $x=1/r$, $w=x^2z$, $\gamma=x^6g=w^2(2w+x+2x^2)$ and $u=rT=Uv$. The critical branch ends at $(x,w)=(0,w_0)$ with $w_0=7/27$. In this section primes denote derivatives in $u$. Introduce
\[
 f_x=((1+xu)^2(1+u))^{1/3},\quad p=f_x',\quad
 y^2(3xp+2y)=\gamma,\quad y(0)=w,\qquad D_1=\frac{-yp'}{2(xp+y)} .
\]
Then $y=x^2Y$ and $y'=xD_1$. The expressions $\bar E=x^2 E$ and $\bar A=x^2 A$ become
\[
 \bar E=\frac{y(xp+y)-x^2 f_xD_1}{xp+y+(1+xu)D_1},\qquad
 \bar A=\frac{w-x^2 h}{1+h}.
\]
With $\eta_x=(f_x-1)/u$, the equation for $h$ multiplied by $x^6$ is
\[
 xu(x^3\eta_x^3-\gamma)h^2+(3wx^2\eta_x^2+2\gamma-w^3)h
 =3w^2\frac{(1+2x)/3-\eta_x}{u}.
\]
The right side has a removable singularity at zero. At $x=0$ the linear coefficient is $3w^3>0$. The implicit functions are analytic near $(0,w_0,0)$. Writing $f_0=(1+u)^{1/3}$ yields
\[
 \bar E|_{x=0}=\frac{w^2}{w-f_0''/2},\qquad
 \bar A|_{x=0}=\frac{w^2}{w+(1+u/3-f_0)/u^2}.
\]

\paragraph{Uniform feasibility.}
Here $g$ is of order $r^6$ and $U=x^5/\gamma$. The inequality $g-r-4-2(g+r)/G>0$ holds for all $G\ge g$ at sufficiently small $x$, so the unrestricted comparison of Lemma~\ref{dual} applies. At $x=u=0$,
\[
 \bar E=\frac{w^2}{w+1/9}\in(0,w),\qquad
 (\bar E^3)'=\frac{3645 w^6}{(9w+1)^4}>0 .
\]
Thus $E$ increases on the whole shrinking interval, including its negative part. Also $d_s$ at the joining point tends to $1-\bar E/w<1$ and is bounded away from 1 throughout the relevant range. This verifies the domain conditions in Section 3 uniformly.

\paragraph{Coefficients.}
Cancel $u$ in the numerator and denominator of $(\bar A^3-\bar E(0)^3)/(\bar E^3-\bar E(0)^3)$. The nonzero derivative just computed gives an analytic expansion
\[
 \R=1/3+\alpha u+\beta u^2+\nu u^3+O(u^4)
\]
with coefficients analytic in $x,w$. At $x=0$ direct division gives
\[
 \alpha(0,w)=\frac{2(27w-7)}{27(9w+1)},\quad
 \alpha_w(0,w_0)=3/5,\quad
 \beta(0,w_0)=46/405,\quad \nu(0,w_0)=-619/4860 .
\]

\newpage
\section{Two exits from the admissible interval}
Let $w_d(x)$ solve $\alpha=0$ near $w_0$. This is the critical curve by uniqueness. Write a subscript $d$ for evaluation there. For $\delta=(\gd-g)/r$ we have
\[
 \gamma=\gamma_d-\delta x^5,\qquad
 -\alpha/U=L_1\delta+O(x^5\delta^2),\qquad
 L_1=(\gamma\alpha_w/\gamma_w)_d .
\]
Indeed $U=x^5/\gamma$ and $\gamma_w>0$. Analytic division removes the apparent singularity at $x=0$. To first order the coefficients are
\begin{align*}
 w_d&=7/27-(253/378)x+O(x^2),&
 (\alpha_w)_d&=3/5-(129/490)x+O(x^2),\\
 L_1&=7/135-(233/1890)x+O(x^2),&
 \beta_d&=46/405-(713/2835)x+O(x^2).
\end{align*}
For example $w_d'(0)=-\alpha_x/\alpha_w$ at $(0,w_0)$. The script \texttt{infinity.py} computes these coefficients both by expansion in this chart and by taking the two highest weighted degrees of the finite formulas, assigning weights 1 and 2 to $r,z$.

Substitution of $u=Uv$ gives $F(v)=-L_1\delta v+\beta_d v^2+O(x^5)$. On any fixed bounded $\delta$ interval the error retains its order under two $v$ derivatives and one $\delta$ derivative by analyticity on a common neighborhood. In particular $F$ is strictly convex, $F(0)=0$, and $F'(0)$ has the sign of $-\delta$. The signs of $F(1)$ and $F'(1)$ decide respectively whether the positive crossing and the minimum are accessible. The prime here denotes a $v$ derivative.

\begin{center}
\profiles\par
\begin{minipage}{.96\linewidth}\small
\textbf{Figure 1.} Limiting profiles $(46/405)v^2-(7/135)\delta v$ on the admissible interval. Circles mark minima. The diamond marks a positive crossing. At $\delta=3$ only the minimum remains inside. At $\delta=5$ the constrained minimum occurs at $G=g$.
\end{minipage}
\end{center}

Each endpoint test has strictly negative $\delta$ derivative for small $x$. The implicit function theorem gives the thresholds $\dd=\beta_d/L_1+O(x^5)$ and $\ds=2\beta_d/L_1+O(x^5)$. The first quotient gives $46/21+(368/1029)x+O(x^2)$. At $\delta=\ds$ the minimum is stationary at $v=1$. Above it the endpoint still minimizes but has nonzero derivative. For $\delta\le0$ the infimum corresponds to the excluded point $v=0$.

\newpage
\section{The deviation from doubling}
The order-five remainder can be resolved without calculating the first five derivatives of the critical curve. Hold $x$ fixed and differentiate in $\gamma$ using $\partial_\gamma=(\gamma_w)^{-1}\partial_w$. Put $\epsilon=x^5$. Expanding at $\gamma_d$ gives
\[
 F(v)=-L_1\delta v+\beta_d v^2+
 \epsilon(A_1\delta^2 v+B_1\delta v^2+C_1v^3)+O(\epsilon^2),
\]
where
\[
 A_1=\half(\partial_\gamma^2(\gamma\alpha))_d,\quad
 B_1=-(\partial_\gamma\beta)_d,\quad C_1=(\nu/\gamma)_d .
\]
All three are functions of $x$. At $x=0$ they equal $3159/4900$, $81/70$ and $-50139/13720$, respectively. With $b=\beta_d/L_1$, substitution in the two endpoint tests yields
\begin{align*}
 \dd&=b+\epsilon(A_1 b^2+B_1 b+C_1)/L_1+O(\epsilon^2),\\
 \ds&=2b+\epsilon(4A_1 b^2+4B_1 b+3C_1)/L_1+O(\epsilon^2).
\end{align*}
Consequently the coefficient of $x^5$ in $\ds-2\dd$ is
\[
 \left.\frac{2A_1 b^2+2B_1 b+C_1}{L_1}\right|_{x=0}
 =\frac{98558613}{672280}>0 .
\]
The next error is $O(x^6)$ because the coefficients depend on $x$.

For the position ratio set $\sigma=-\alpha>0$. The two small roots in $u$ satisfy
\[
 u_\times=\sigma/\beta-\nu \sigma^2/\beta^3+O(\sigma^3),\qquad
 u_*=\sigma/(2\beta)-3\nu \sigma^2/(8\beta^3)+O(\sigma^3).
\]
Both roots contain a factor $\sigma$, so division is uniform even for $\delta\downarrow0$. Thus
\[
 \frac{G_*}{G_\times}=\frac{u_\times}{u_*}
 =2-\frac{\nu \sigma}{2\beta^2}+O(\sigma^2)
 =2+\left(\frac{83565}{16928}+O(x)\right)\sigma .
\]
Since $\sigma=O(x^5)$, this proves Theorem~\ref{infinite}. In fact if $w\to w_0$ and a positive crossing remains admissible, $\sigma=O(U)$ follows from its equation, forcing $w-w_d=O(x^5)$ and bounded $\delta$. Relative proximity to $\gd$ alone does not suffice.

\paragraph{A numerical comparison.}
Direct bisection of the two endpoint tests in the unexpanded formulas gives the following enclosures, rounded here. The last column approaches $98558613/672280\simeq146.60352$. It is calculated before rounding either threshold.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$r$ & $\delta_\times$ & $\delta_*$ & $r^5(\delta_*-2\delta_\times)$\\\midrule
100&2.1944854160&4.3889708477&156.08104\\
1000&2.1908379559&4.3816759118&147.50839\\
10000&2.1905119945&4.3810239891&146.69360\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Limitations.}
The argument proves existence of a sufficiently large $r$ for each bounded range of $\delta$. The numerical checks below do not specify a universal starting value. At fixed finite parameters, additional changes involving the other width constraints can occur outside the small-$T$ interval of the proof.

\newpage
\section{Reproduction and checks}
The supplement separates exact polynomial calculations from finite numerical examples. Run \texttt{python infinity.py} in the directory containing \texttt{critical.py}, with assertions enabled. The first script imports the second, which executes its own tests. The exact part uses rational operations in SymPy \cite{sympy}. Run \texttt{python verify.py} for all seventeen comparisons with the supplied logs.
\begin{enumerate}
\item Compute the coefficients from Section 4 by truncated series arithmetic. Test the column signs, the four root brackets and the transformation of the edge polynomial.
\item Form both resultants, remove the specified factors by exact division, and check the signs after each change of variable. Bound the lower endpoint by rational arithmetic and evaluate the two highest-weight forms for the upper endpoint.
\item Expand in $u$ at $x=0$ and differentiate once in $x$. Compare the expansion with the weighted coefficients of Section 4. In this comparison $M$ agrees with $\mu$ along the critical curve, so the check takes a derivative along that curve.
\item Compute the coefficient of the threshold difference from the derivatives in Section 8. No fit to the finite examples is used.
\end{enumerate}

For illustration, \texttt{python sample.py} uses 480-bit ball arithmetic \cite{arb} and brackets roots by bisection. In the table $\delta=1$ and the last column resolves a small deviation from two. It tends to $(83565/16928)(7/135)$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$r$ & $v_*$ & $v_\times$ & $(G_*/G_\times-2)/U$\\\midrule
100 &0.2278438474&0.4556876950&0.255687012\\
1000 &0.2282231776&0.4564463553&0.255944072\\
10000 &0.2282571386&0.4565142773&0.255964262\\\bottomrule
\end{tabular}
\end{center}
At these three values of $r$ the endpoint sign pairs $(F(1),F'(1))$ for $\delta=1,3,5$ are respectively $(+,+),(-,+),(-,-)$. The computations certify signs at specific points. The uniqueness and uniformity statements use the preceding analytic argument.

\newpage
\appendix
\section{From a multiplier observation to the coefficient problem}
\label{app:response}
This appendix explains what a displacement and a width measure. Inverse optimization can infer parameters from noisy observations of solutions, as in Aswani, Shen and Siddiq \cite{ass}. We ask a deterministic question. How accurately can a single rounded component imitate the entire response of two components when their separation shrinks? The observable is an optimal dual multiplier ratio. The number of observations and a noise distribution play no role.

\paragraph{Two linear requirements.}
For finitely many Euclidean blocks let $p_i,q_i$ be vectors and minimize $\max_i\|u_i\|_2$ subject to $\sum p_i\cdot u_i\ge1$ and $\sum q_i\cdot u_i\ge c$, where $c>0$. Under strict feasibility, convex duality \cite[Chap.~5]{bv} gives the value
\[
 \sup_{X\ge0}\frac{1+cX}{H(X)},\qquad H(X)=\sum_i\|p_i+Xq_i\|_2 .
\]
Indeed the dual variables $\ell,m\ge0$ maximize $\ell+cm$ subject to $\sum_i\|\ell p_i+m q_i\|_2\le1$, by the dual norm of the block maximum. Take $X=m/\ell$ and include the limiting direction when $\ell=0$. Each nonconstant term is $h_i q_{\beta_i}(X-\xi_i)$ with $q_b(t)=\sqrt{t^2+b^2}$, $h_i=\|q_i\|_2$, $\xi_i=-p_i\cdot q_i/h_i^2$ and $\beta_i=\|p_i+\xi_i q_i\|_2/h_i$. Conversely such a term is realized by $p_i=h_i(-\xi_i,\beta_i)$ and $q_i=h_i(1,0)$.

\paragraph{Model.}
Write $\mathcal L_H(c)$ for the maximizing $X$. Fix $\xi,h>0$ and a positive strictly convex $C^3$ background $F_0$ on $X\ge0$. For separation $s\downarrow0$ put
\begin{align*}
 H_2(X)&=F_0(X)+h[(1-\omega)q_\beta(X-\xi)+\omega q_\beta(X-\xi-s)],\\
 H_1(X)&=F_0(X)+h q_\rho(X-\xi-b),\qquad H_0(X)=F_0(X)+h|X-\xi|.
\end{align*}
Take a compact positive control interval $I$ and a fixed compact candidate set containing a relative neighborhood of $(b,\rho)=(0,0)$ in $\rho\ge0$. Assume the maximizers lie in a common compact subinterval of $(0,\infty)$ on which $F_0''$ is bounded below by a positive constant. The residual $N_H=cH-(1+cX)H'$ decreases strictly, with downward jumps at corners. A jump containing zero selects the corner. These facts give uniqueness and continuity of the response.

Set $\kappa=F_0''(\xi)$ and, for $\sigma=\pm1$, let
\[
 c_\sigma=\frac{F_0'(\xi)+\sigma h}{F_0(\xi)-\xi(F_0'(\xi)+\sigma h)},\qquad
 g_\sigma=\frac{hc_\sigma}{(1+c_\sigma\xi)\kappa}.
\]
Assume positive denominators and $c_\pm$ interior to $I$. The limiting response $L_0=\mathcal L_{H_0}$ is constant at $\xi$ precisely on $[c_-,c_+]$.

\newpage
\subsection{The uniform response error}
Set $r=g_-\ge2$, $g=g_+$ and
\[
 G=\max\left\{1,\sup_{c\in I\setminus[c_-,c_+]}
 \frac{hc}{(1+cL_0(c))F_0''(L_0(c))}\right\}.
\]
Taking the exterior limits gives $G\ge g>r$. Let $0\le\omega\le1$ and take
\[
 \frac{h\beta^2}{2\kappa s^3}\to A=a^3>0,\qquad
 \frac{2h\omega}{\kappa s}\to Q>0 .
\]
In this appendix $A$ denotes the input coefficient. Write $D_s(b,\rho)=
\|\mathcal L_{H_1}-\mathcal L_{H_2}\|_{\infty,I}$.

\begin{theorem}\label{thm:bridge}
For $b/s\to k$, $h\rho^2/(2\kappa s^3)\to B\ge0$,
\[
 \frac{D_s(b,\rho)}s\longrightarrow
 D(k,B)=\max\{G|k|,\ \sup_{(\sigma,v)\in\{\pm1\}\times\mathbb R}
 |Y_\sigma(v)-y_\sigma(v)|\},
\]
where the supremum ranges over pairs $(\sigma,v)$ and the inverse relations are
\[
 v=y-A/y^2-J,\quad y>0,\qquad
 v=Y+g_\sigma k-B/(Y-\sigma k)^2,\quad Y>\sigma k .
\]
Here $J=0$ on the left. On the right it is $Q$ for $y<1$, zero for $y>1$, and any value in $[0,Q]$ for $y=1$. For $B=0$ use $Y=\max(\sigma k,v-g_\sigma k)$. Moreover
\[
 \lim_{s\downarrow0}s^{-1}\min_{b,\rho}D_s(b,\rho)=\min_{k\in\mathbb R,\,B\ge0}D(k,B).
\]
For $d>0$, $G|k|\le d$ and $d+k<1$, a width with $D(k,B)\le d$ exists exactly when \eqref{eq:width} is feasible at $t=k/d$.
\end{theorem}

\begin{proof}
For a sequence tending to $c_\sigma$ use the coordinate
\[
 v_s=\frac{\sigma(cF_0(\xi)/(1+c\xi)-F_0'(\xi))-h}{\kappa s}.
\]
At $X=\xi+\sigma s l$ with fixed $l>0$, the signed residual $\sigma N_{H_2}/((1+c\xi)\kappa s)$ equals $v_s-l+A/l^2+J+o(1)$ away from the right-hand break $l=1$. Indeed the main signed slope is $1-\beta^2/(2s^2 l^2)+o(s)$, and the weak slope reverses only on the right for $l<1$. The value correction due to the weak term is $O(\omega s)$. For $H_1$ at $l>\sigma k$ the expansion is $v_s-l-g_\sigma k+B/(l-\sigma k)^2+o(1)$. The term $-g_\sigma k$ comes from translating the linear part of the norm.

\newpage
If $v_s$ has a finite limit, the signed residuals diverge positively at fixed trial points on the other side of the respective main centers. Monotonicity in $l$ therefore brackets the two scaled responses between trial points arbitrarily close to the stated inverses. Trials on both sides of 1 give the entire vertical interval for $J$. Trials on both sides of $\sigma k$ give the clipped formula when $B=0$. Every finite $v$ occurs because the derivative of $cF_0(\xi)/(1+c\xi)$ is positive.

For clarity, consider any sequence of controls and extract a convergent subsequence. If its limit is interior to the constant interval, trials a distance $\varepsilon s$ to either side of each main center have opposite signs for every fixed $\varepsilon>0$. The error divided by $s$ tends to $|k|$. At an exterior limit $c$ both responses stay away from $\xi$. Rounding changes slopes by $O(s^3)$ there and the weak translation changes values by $O(s^2)$. Subtracting the two residual equations and using $N_{H_0}'=-(1+cX)F_0''$ gives the absolute error coefficient
\[
 |k|hc/[(1+cL_0(c))F_0''(L_0(c))].
\]
At an endpoint with $v_s\to-\infty$ the same fixed trials give scaled outward locations $0,\sigma k$. For $v_s\to+\infty$ both outward distances tend to zero by continuity of the unique limiting maximizer, yet exceed any fixed multiple of $s$ by the residual tests. At either distance $l_s$ the rounding errors in slope and value are $O(s^3/l_s^2)$ and $O(s^3/l_s)$, both $o(s)$. The exterior subtraction now gives $g_\sigma|k|$. This exhausts all subsequences, proving the upper bound. Fixed controls and the realizable finite $v$ give the reverse bound.

\paragraph{Compactness of near minimizers.}
Choosing $(b,\rho)=(0,\beta)$ gives $O(s)$ error. For any sequence with such error, compactness and response convergence imply $b,\rho\to0$. Indeed a smooth candidate at $\xi$ cannot have the same maximizer there at two distinct controls, since $H_1(\xi)>0$. Hence every limiting candidate has its corner at $\xi$. At the plateau control with $cF_0(\xi)/(1+c\xi)=F_0'(\xi)$ the candidate maximizer is $\xi+O(s)$. If $\rho>0$, put $l=X-\xi-b$ there. Stationarity gives $l/q_\rho(l)=O(s+q_\rho(l))=o(1)$, whence $|b|=O(s+\rho)$. For zero width the location must be the corner, since either smooth slope would give $\pm1=o(1)$.

At $c_-$ the fitted location is again $\xi+O(s)$. For positive width its new offset $l$ satisfies
\[
 \frac{\rho^2}{2q_\rho(l)^2}\le1+l/q_\rho(l)=O(s+\rho).
\]
Hence $\rho^2=O((s+\rho)^3)$. A subsequence with $\rho\ge s$ would give $1=O(\rho)$, forcing a contradiction. Thus $\rho=O(s^{3/2})$ and $b=O(s)$. Scaled minimizers have convergent subsequences. Their limits attain the infimum by the sequence limit already proved and the recovery choices $b=sk$, $\rho=s^{3/2}\sqrt{2\kappa B/h}$ for every fixed pair.

\newpage
\paragraph{Eliminating the fitted width.}
For a given $B$ and $G|k|\le d$, insert $y-d\le Y\le y+d$ in the increasing inverse relation. At every point of the target graph the exact bounds are
\begin{align*}
 [y-d-\sigma k]_+^2[A/y^2+J+g_\sigma k-d]_+&\le B,\\
 B&\le(y+d-\sigma k)^2(A/y^2+J+g_\sigma k+d).
\end{align*}
The clipped inverse gives the same inequalities at zero width. Taking the infimum of the upper bounds over the left graph and the two parts of the right graph gives $L,R,V$ respectively. Each is at least $A$. All lower bounds for $J=0$ are at most $A$. For $J=Q$ and $Q+gk-d>0$, the lower bound increases on $d+k<y\le1$ because both $(1-(d+k)/y)^2$ and $(y-d-k)^2$ increase. Otherwise it is at most $A$. The vertical interval adds only its extreme requirements. Consequently any feasible $B<A$ can be replaced by $A$. After this replacement the lower bound is exactly $\max\{A,(1-d-k)^2[A+Q+gk-d]_+\}$, proving \eqref{eq:width} for the existence question.
\end{proof}

\subsection{Realizing all sensitivity triples with Euclidean blocks}
\begin{lemma}
Each $2\le r<g\le G<\infty$ occurs for a finite sum of block norms on a suitable control interval.
\end{lemma}
\begin{proof}
Take $h=(g-r)/2$, $m=(g+r)/2$, $0<\xi<1/g$ and a small $\tau>0$. With $u=X-\xi$ choose
\[
 F_0(X)=1-h\tau^2+mu+h\tau\sqrt{u^2+\tau^2}.
\]
The affine part is positive on $X\ge0$ for small $\tau$ and is itself a scalar norm there. The other term is a planar norm. At $\xi$ the value, slope and curvature are $1,m,h$, so $g_-=r,g_+=g$. The affine block alone permits strict feasibility by positive scaling.

On the right put $H=F_0+hu$. Stationarity gives $c=H'/(H-XH')$, increasing with derivative $HH''/(H-XH')^2$ while the denominator of $c$ is positive. The exterior sensitivity is $S=hH'/(HH'')$. At $u=0+$ it is $g$ with derivative $h-g^2<0$. At $u=K\tau$ it tends to $g(1+K^2)^{3/2}$ as $\tau\downarrow0$. Choose fixed $K$ making this exceed $G$. The denominator $H-XH'$ converges uniformly to $1-\xi g>0$ on this shrinking interval. For $G>g$ stop at the first hit of $G$. For $G=g$ stop in the initial decreasing segment. On the left extend slightly past $c_-$, where the limiting sensitivity is $r<g$. The resulting compact window has the required supremum. Strict residual signs outside its response range persist for small perturbations, allowing a fixed compact candidate neighborhood.
\end{proof}

\newpage
\subsection{Zero width and compact convergence}
\label{sec:zero}
Let $\psi_B(p)$ be the positive solution of $u-B/u^2=p$ for $B>0$, and let $\psi_0(p)=[p]_+$. Then
\[
 Y_\sigma(v)=\sigma k+\psi_B(v-(g_\sigma+\sigma)k).
\]
At $B=0$ this formula applies both to exactly sharp candidates and to positive widths with $\rho=o(s^{3/2})$. For example, at the clipping control $v=(g_\sigma+\sigma)k$ the outer trial at $l=\sigma k+\varepsilon$ has limiting signed residual $-\varepsilon$. The trial at $l=\sigma k-\varepsilon$ is on the opposite side of the corner and has positive residual for all sufficiently small $s$. No derivative at the corner is needed. Likewise, on the right target graph the trials $1\pm\varepsilon$ bracket the solution even at $v=1-A-Q$ and $v=1-A$, because $l-A/l^2$ is strictly increasing.

\begin{lemma}\label{modulus}
The limiting error has the following global modulus and sharp-candidate formula:
\begin{align*}
 |D(k,B)-D(k',B')|&\le G|k-k'|+|B-B'|^{1/3},\\
 D(k,0)&=\max\left\{G|k|,\max_{\sigma=\pm1}
 \left[y_\sigma((g_\sigma+\sigma)k)-\sigma k\right]\right\}.
\end{align*}
The convergence in Theorem~\ref{thm:bridge} for the exact recovery choices is uniform on every compact set of $(k,B)\in\mathbb R\times[0,\infty)$.
\end{lemma}
\begin{proof}
The maps $\psi_B$ are increasing in the weak sense and 1-Lipschitz in $p$. Holding $B$ fixed, a secant slope of $Y_\sigma$ in $k$ is a convex combination of $\sigma$ and $-g_\sigma$. Holding $p$ fixed instead, put $u=\psi_B(p)$ and $b\ge0$. Since $u\ge[p]_+$ and $u^2(u-p)=B$ also at $B=0$,
\[
 (u+b)^2(u+b-p)-B=2ub(u-p)+b^2(u-p)+b(u+b)^2\ge b^3 .
\]
Thus $0\le\psi_{B+b^3}(p)-u\le b$. Taking suprema gives the modulus. The exponent for the inverse itself is attained at $p=B=0$.

The target inverse is nondecreasing and 1-Lipschitz, including its horizontal segment. Hence $y_\sigma-Y_\sigma$ for $B=0$ increases weakly up to the clipping control and decreases weakly afterwards. Its two tail limits are $-\sigma k$ and $g_\sigma k$. Their absolute values are covered by $G|k|$, giving the formula.

If compact uniform convergence failed, a sequence of violating pairs would have a converging subsequence. The sequence limit in Theorem~\ref{thm:bridge} and continuity of $D$ would give a contradiction.
\end{proof}

\newpage
\subsection{A quantitative exclusion of narrow fits}
\begin{theorem}\label{exclusion}
Write $d_*=\min D$ and
\[
 C_0=2(1+1/G)(A+Q)+1+g/G .
\]
For every $k\in\mathbb R$ and $B\ge0$,
\[
 D(k,B)\ge d_*+\frac{[A-B]_+}{C_0}.
\]
Every minimizing pair satisfies $d_*>0$, $d_*+k<1$ and
\[
 B=(1-d_*-k)^2(A+Q+gk-d_*)=\min\{L,R,V\}\ge A
\]
at $t=k/d_*$. Equality $B=A$ is possible only for $G=g$ and $k=-d_*/g$.
\end{theorem}
\begin{proof}
The graph bounds in Theorem~\ref{thm:bridge} remain valid for any tolerance $d\ge G|k|$, with positive parts retained. At $d=0$ they require $k=0$ and simultaneously $B\ge A+Q$ and $B\le A$, which is impossible. For $d=D(k,B)>0$ keep $t=k/d$ fixed and vary the tolerance $b$ and displacement $bt$ together. The lower test at the right break is
\[
 H_t(b)=[1-b(1+t)]_+^2[A+Q-b(1-gt)]_+ .
\]
In particular $H_t(d)\le B$. All upper bounds are at least $A$ at every $b\ge0$. Precisely as in the width elimination, $H_t(b)\le A$ suffices for the choice $B'=A$, even when $b(1+t)\ge1$. The other lower tests are then at most $A$.

The function $H_t$ decreases strictly while positive, starts at $A+Q$ and reaches zero. Its Lipschitz constant on $[0,\infty)$ is at most $C_0$ by the product rule. If $B<A$, the unique $b_0$ satisfying $H_t(b_0)=A$ obeys $d_*\le b_0<d$. Therefore
\[
 C_0(d-d_*)\ge C_0(d-b_0)\ge A-H_t(d)\ge A-B .
\]
This proves the bound, including the trivial case $B\ge A$.

At an optimum $H_t(d_*)\ge A$ by the same reduction. If it were strictly below the minimum upper bound, a slightly smaller tolerance would remain feasible by continuity, choosing the new lower bound as width. Continuity follows from the unrestricted minimum of $I$ and its truncation at $l=1$, using the limiting infimum $A$ for $R$ at zero load argument. Thus both bounds equal $B$ and $d_*+k<1$. Since $r<g\le G$, $L>A$, and since $Q>0$, $V>A$. The unrestricted comparison for $R$ gives $R>A$ unless $1+gt=0$, which requires $G=g$ and $t=-1/g$.
\end{proof}

\newpage
\subsection{Selection and the two edges of the weak component}
Let $\mathcal M$ be the set of pairs minimizing $D$. For any sequence of fits whose error differs from the finite minimum by $o(s)$, the compactness proof in Theorem~\ref{thm:bridge} yields
\[
 \operatorname{dist}\left((b/s,h\rho^2/(2\kappa s^3)),\mathcal M\right)\to0,\qquad
 \liminf_{s\downarrow0}\rho/\beta\ge1 .
\]
Indeed every convergent subsequence of the scaled fits has its limit in $\mathcal M$, and Theorem~\ref{exclusion} bounds its second coordinate from below. In particular, restricting candidates to $\rho=o(s^{3/2})$ costs at least $A/C_0$ in the limiting error coefficient. This last assertion also follows along any subsequence with bounded scaled error, since the compactness argument only requires $O(s)$ error.

A finer scale appears at the two ends of the constant part of the right inverse. The next statement uses exact input scaling, a stronger assumption than the limits in Theorem~\ref{thm:bridge}.
\begin{lemma}\label{edge}
Let $\beta^2=2\kappa A s^3/h$, $\omega=\kappa Qs/(2h)$, and take $\epsilon\in\{-1,1\}$. Choose the control $c_s$ by the right coordinate
\[
 v_s=1-A-(1-\epsilon)Q/2+s^{1/3}\theta .
\]
For bounded $\theta$,
\[
 \mathcal L_{H_2}(c_s)=\xi+s+\epsilon s^{4/3}p_\epsilon(\theta)+o(s^{4/3})
\]
uniformly, where $p_\epsilon(\theta)>0$ is the unique solution of
\[
 (1+2A)p-\frac{\kappa A Q}{2h p^2}=\epsilon\theta .
\]
\end{lemma}
\begin{proof}
At $l=1+\epsilon s^{1/3}p$ with $p$ in a compact subinterval of $(0,\infty)$, retain the full weak slope in the right residual. After division by $(1+c_s\xi)\kappa s$ it is
\[
 v_s-l+A/l^2+
 \frac Q2\left(1-\frac{l-1}{\sqrt{(l-1)^2+2\kappa As/h}}\right)+O(s).
\]
The main slope remainder before division is $O(s^2)$ because $l$ stays away from zero. The weak value contribution is $O(\omega s)$, and the background remainder is $O(s^2)$. Expanding the displayed weak slope gives the signed residual
\[
 s^{1/3}\left[\theta-\epsilon\left((1+2A)p-\frac{\kappa A Q}{2hp^2}\right)\right]+O(s^{2/3}).
\]
The expression in parentheses increases strictly from $-\infty$ to $+\infty$. For bounded $\theta$ the roots stay in a common compact positive interval. Bracketing each by fixed small offsets and using residual monotonicity proves the uniform claim.
\end{proof}
This local correction concerns the target location. Appendix~\ref{app:selection} optimizes over the moving contact and the fitted parameters to resolve the minimized error.

\newpage
\section{Interpretation and scope}
\begin{lemma}[Optimal fits at a tie]
At any two-point tie of Section 3, take $Q=d\max q$. Then the minimum in Theorem~\ref{thm:bridge} is $d$. Its minimizing pairs are precisely
\[
 (k,B)=(dt,(a+df(t))^3),\qquad t\in\{n,T\},
\]
with $n=0$ at the initial tie.
\end{lemma}
\begin{proof}
For fixed $t$, the necessary upper bound on the load at tolerance $b>0$ (here $b$ replaces $d$) is
\[
 bq(t;b)=b(1-gt)+(a+bf(t))^3/(1-b(1+t))^2-a^3 .
\]
It increases strictly for $0<b\le d$, since $gt\le1$, $f>0$ and $1+t>0$. Taking the maximum on the same compact interval preserves strict increase. No smaller positive tolerance can work. At $d$, equality requires a maximizing $t$, and the right graph at $y=1,J=Q$ forces $B\ge L$, even before any width replacement. The left graph forces $B\le L$. Lemma~\ref{dual} supplies both fits.
\end{proof}
Thus either pair gives error $sd+o(s)$ by recovery. Exact minimizers at nonzero separation may select just one of them. Every accumulation point of the scaled exact minimizers must belong to the pair set by compactness.

The finite-block construction shows why the second limit can be examined independently. For example, take $(r,g)=(4,8)$, $\xi=\tau=1/100$. Then $h=2,m=6$, and at $u=\tau$ the right sensitivity exceeds 16 while $H-XH'>0$. The first hit therefore realizes $G=16$. Changing the control window changes $G$ without changing the endpoint slopes. As $r$ grows one can choose a new background and window for each triple. This realization does not give simultaneous estimates for data with shrinking separation and varying background.

\paragraph{A pair of fitted components.}
Keep $r=4,g=8$ and realize $G=1000$ by the same construction with a sufficiently small $\tau$. At the first tie the explicit formulas in Section 3 give, to the precision shown,
\[
 a\simeq0.80039911,\quad d\simeq0.09980044,\quad Q\simeq0.48723332.
\]
The scaled pairs $(k,B)$ are approximately $(0,0.72948503)$ and $(0.00009980044,0.72997014)$. To check this finite example, the monotonicity argument in Appendix~\ref{app:checks} applies throughout the interval. Equality of endpoint values and $a>a_0$ then imply $a<E(T)$, since otherwise $q$ would decrease strictly. For $0\le t\le T$, the minimizer defining $R$ is $l=1$ because $a<1$. Writing $b_1=1-t$, the difference
\[
 (R-L)/d=(1+gt)(1+b_1d)^2+a^3(2b_1+b_1^2d)-3a^2 f-3ad f^2-d^2 f^3
\]
decreases in $a$ up to $0.81$ since $0.81(2+d)<2$. Direct interval evaluation at $0.81$ and the computed $d$ gives a lower bound of $0.08$. The test $(1-T)^2>8T$ handles $V$. Thus the example satisfies the same feasibility comparison as Lemma~\ref{dual}.

\newpage
\section{Selection at small positive separation}\label{app:selection}
The limiting tie of Appendix B need not persist at the same load. The relevant correction comes from the lower width constraint at the right break. Its worst control is free to move, so evaluating the correction only at a fixed edge in Lemma~\ref{edge} would give the wrong optimization problem.

Fix a background and a two-point tie as in Appendix B, with tolerance $d$, load $Q=d\max q$, and positions $t_1=n$, $t_2=T$. Assume $G>g$, $R>L$ and $V>L$ at both fits. The last two conditions concern the upper constraints only. Keep $a$ fixed, set $A=a^3$ and take
\[
 \varepsilon=s^{1/3},\qquad
 \beta^2=2\kappa A s^3/h,\qquad
 \omega=\kappa s(Q+\varepsilon\theta)/(2h).
\]
Use the abbreviations
\[
 W_i=1-d(1+t_i),\quad Z_i=\frac{a+df(t_i)}{W_i},\quad
 K=\frac{\kappa A Q}{2h},\quad b_i=Z_i^3-A>0 ,
\]
\[
 J_i=1-gt_i+3f(t_i)Z_i^2+2(1+t_i)Z_i^3,\qquad
 \mathcal H_i(\theta)=\frac{3(Kb_i^2)^{1/3}-\theta}{J_i}.
\]
Here $J_i>0$ is the tolerance derivative of the limiting load at fixed $t_i$. Work in two small disjoint closed balls around the scaled fits $(dt_i,(a+df(t_i))^3)$ in $(k,B)$ coordinates. Let $m_{s,i}$ be the minimum of the unscaled response error over each ball using $b=sk$ and $\rho=(2\kappa B/h)^{1/2}s^{3/2}$.

\begin{theorem}\label{selection}
Uniformly for $\theta$ in each fixed compact interval,
\[
 m_{s,i}=sd-s^{4/3}\mathcal H_i(\theta)+o(s^{4/3}),\qquad
 \min_{b,\rho}D_s(b,\rho)=sd-s^{4/3}\max_i \mathcal H_i(\theta)+o(s^{4/3}).
\]
If the gains differ at a fixed $\theta$, every scaled exact minimizer converges to the fit with larger gain. If $J_1\ne J_2$, there is a load adjustment
\[
 \theta_s=\theta_c+o(1),\qquad
 \theta_c=\frac{\mathcal H_2(0)-\mathcal H_1(0)}{1/J_2-1/J_1},
\]
for which at least two distinct exact minimizers coexist for each sufficiently small $s>0$.
\end{theorem}

Appendix~\ref{app:second} removes the condition $G>g$ for nondegenerate ties. Strict auxiliary upper constraints are still assumed. The two balls permit simultaneous changes of center and width. They impose no rate on convergence of the optimizing positions.

\newpage
\subsection{The two active width tests}
Write $\ell$ for the target's scaled outward location, $b'$ for a trial scaled tolerance near $d$, and $k$ for a scaled center near $dt_i$. In this proof $B$ is near the corresponding positive limiting width. Put
\[
 W=1-b'-k,\qquad
 M=W^2(A+Q+gk-b'),\qquad
 L_{b',k}=(a+b'f(k/b'))^3 .
\]
These expressions are smooth in a full neighborhood of the limiting pair, even for a trial ratio just outside $[-T,T]$. The extension also permits the small exterior displacement analyzed in Appendix D.

On either side, the control corresponding to a prescribed target point $X=\xi+\sigma s\ell$ is obtained from $c=H_2'(X)/(H_2(X)-XH_2'(X))$. For $\ell$ in a compact positive interval the denominator stays positive and $c=c_\sigma+O(s)$, by the endpoint hypotheses and the $O(s)$ weak weight. Such controls belong to $I$. At these controls the normalized target residual gives
\[
 v_s=\ell-A/\ell^2-J_s(\ell)+O(s),\qquad
 J_s(\ell)=\frac{Q+\varepsilon\theta}{2}
 \left(1-\frac{\ell-1}{\sqrt{(\ell-1)^2+2\kappa As/h}}\right)
\]
on the right, with $J_s=0$ on the left. The remainder is uniform, since the weak slope was kept exact and the weak value correction is $O(s^2)$. For the fitted outward coordinate $l$ the signed residual is
\[
 v_s-l-g_\sigma k+B/(l-\sigma k)^2+O(s)
\]
uniformly when $l-\sigma k$ stays in a compact positive interval. The exact signed residual decreases with $l$, with slope bounded away from zero by background curvature.

On the left, testing $l=\ell+b'$ therefore gives the necessary upper bound
\[
 B\le(\ell+b'+k)^2(A/\ell^2+rk+b')+O(s).
\]
Its leading term is minimized at $\ell=a[(b'+k)/(b'+rk)]^{1/3}$, giving $L_{b',k}$. On the right, near $\ell=1$, testing $l=\ell-b'$ gives the lower bound
\[
 B\ge M_s(\ell)+O(s),\qquad
 M_s(\ell)=(\ell-b'-k)^2(A/\ell^2+gk-b'+J_s(\ell)).
\]
These tests are reversible up to a uniform $O(s)$ tolerance in scaled location: an $O(s)$ residual violation costs at most $O(s)$ in location by the slope bound. Along the active tests the factors multiplying the residuals stay bounded above and away from zero.

\newpage
\subsection{Optimization at the rounded break}
For any sequences $b'\to d$, $k\to dt_i$, the supremum over a sufficiently small fixed closed neighborhood of $\ell=1$ satisfies
\begin{equation}\label{eq:soft}
 \max_\ell M_s(\ell)=M+\varepsilon W_i^2
 \bigl(\theta-3(Kb_i^2)^{1/3}\bigr)+o(\varepsilon).
\end{equation}
Indeed replace $J_s$ by $Q$ and call the resulting smooth function $M^0$. Its derivative at 1 tends to
\[
 2W_i(A+Q+gdt_i-d)-2A W_i^2=2W_i^2 b_i,
\]
where the tie gives $W_i^2(A+Q+gdt_i-d)=W_i^3 Z_i^3$. In particular the derivative is strictly positive in a fixed neighborhood. At $\ell=1-\varepsilon p$ for $p$ in a compact positive interval,
\[
 M_s(\ell)=M+\varepsilon W_i^2
 \left(\theta-2b_i p-\frac{K}{p^2}\right)+o(\varepsilon).
\]
The loss is least at $p=(K/b_i)^{1/3}$.

To justify this maximization, a trial at that $p$ gives $M-O(\varepsilon)$ or better. On the right half of a small enough neighborhood, $J_s\le(Q+\varepsilon\theta)/2$, excluding it by a fixed gap. On the left write $u=1-\ell$. The loss relative to the smooth function with full load $Q+\varepsilon\theta$ is bounded below by $c_1 s/(u^2+s)$ for some $c_1>0$, by rationalizing $1-u/\sqrt{u^2+2\kappa As/h}$. The smooth loss from moving left is at least $c_2 u$. Thus a maximizing sequence satisfies $u+s/(u^2+s)=O(\varepsilon)$, forcing $u/\varepsilon$ into a compact positive interval. This proves \eqref{eq:soft} and locates the worst target point on the inner side of the break.

\paragraph{Why no other test contributes at this order.}
For sequences approaching fit $i$, apply the control subsequence classification of Theorem~\ref{thm:bridge}. In the plateau interior and the infinite endpoint tails the limiting error is strictly below $d$ since $g<G$. At finite endpoint coordinates the left upper test has its unique contact at the minimizing $\ell$ above. The right upper tests have strict slack by hypothesis. Lower tests with zero jump are at most $A<B$. On the right with full jump the only lower contact is at $\ell=1$, since $Q+gdt_i-d>0$ and the lower bound increases strictly up to the break wherever positive. Intermediate jumps there have strict slack unless the full jump is approached. These observations localize every potentially binding finite endpoint test to the two neighborhoods already treated.

\newpage
\subsection{Reoptimization and proof of Theorem~\ref{selection}}
For a control converging to a fixed exterior point, the scaled error equals
\[
 |k|\frac{hc}{(1+cL_0(c))F_0''(L_0(c))}+O(s)
\]
at the current control $c$. The remainder is uniform on compact exterior sets by Taylor expansion away from both centers, using $F_0\in C^3$ and the curvature bound. Since $G>g$, the supremum defining $G$ is attained away from the endpoints. In particular a feasible tolerance must satisfy $G|k|\le b'+O(s)$.

By compact convergence and Appendix B, each constrained minimizer converges in scaled coordinates to its ball's center, and its scaled tolerance $b'=m_{s,i}/s$ tends to $d$. The same assertions hold for varying bounded $\theta$ by extraction, because the input limits are unchanged. Put $t=k/b'$ and
\[
 \Phi(b',t)=b'(1-gt)+\frac{(a+b'f(t))^3}{(1-b'(1+t))^2}-A .
\]
The width enters the two inequalities with opposite unit coefficients. Adding them with the nonnegative dual weights $(1,1)$ eliminates it without fixing the center. Since $L_{b',k}-M=W^2(\Phi(b',t)-Q)$, the necessary inequality is
\[
 \Phi(b',t)-Q\ge-\varepsilon J_i \mathcal H_i(\theta)+o(\varepsilon).
\]
Projecting $t$ onto $[-T,T]$ changes $\Phi$ by $O(s)$. At $d$ the projected value is at most $Q$. The mean value theorem in $b'$ gives an upper bound $(J_i+o(1))(b'-d)+O(s)$ for the left side. Division by the positive derivative yields $b'\ge d-\varepsilon \mathcal H_i(\theta)+o(\varepsilon)$.

For the reverse bound, fix $\zeta>0$ and set
\[
 b'=d-\varepsilon \mathcal H_i(\theta)+\varepsilon\zeta,\qquad
 k=b't_i,\qquad B=L_{b',k}.
\]
The right lower test has positive slack $\varepsilon W_i^2 J_i\zeta+o(\varepsilon)$ by \eqref{eq:soft}. The left upper test costs at most $O(s)$ in scaled location, and $G|k|\le b'$. The scaled pair stays in the chosen ball because it tends to the center. If the scaled error exceeded $b'$ by a positive multiple of $\varepsilon$ along a subsequence, a maximizing control would fall into one of the cases above, all excluded. Sending $\zeta$ to zero gives the claimed expansion. The sequence argument proves uniformity on compact $\theta$ intervals.

Every global minimizer belongs to one of the balls for small $s$ by compactness, uniformly on these intervals. The gain comparison follows. For unequal slopes the continuous difference of the two ball minima changes sign across any fixed small interval about $\theta_c$ for all sufficiently small $s$. A zero in such a fixed interval must tend to $\theta_c$ by the uniform expansion. At this zero the disjoint balls supply distinct global minimizers. Continuity follows by minimizing a continuous function over each fixed compact ball, since both responses are unique. This proves the theorem. \hfill$\square$

\newpage
\subsection{Two opposite selections}
At the original load $\theta=0$, even initial ties can select different branches. For fixed $r,g$ with $a_0<1$ take $T\downarrow0$ along the initial ties. The strict upper constraints hold for small $T$: at zero the unrestricted minimizer for $R$ is below 1 and the $V$ comparison is strict. Define
\[
 S_0=z-z^4+3(1+z)a_0^3 .
\]
For $S_0\ne0$, the sign of $\mathcal H_2(0)-\mathcal H_1(0)$ for all sufficiently small positive $T$ is the sign of $S_0$.

To see this, extend the gain formula as a smooth function of $t$ from zero to $T$, holding $a,d,Q$ fixed at the tie. Write $Z=(a+df)/(1-d(1+t))$. At $t=0$, $Z=z$, $Z'=h_0(f'(0)+z)>0$ in the limit. Differentiating the logarithm of the gain at the collapsed tie gives
\[
 Z'\left(\frac{2z^2}{z^3-a_0^3}
      -\frac{6z(1+z)}{1+3z^2+2z^3}\right).
\]
Here $3f'(0)z^2+2z^3=g$ cancels the explicit derivative terms in the denominator. Multiplying the parentheses by $(z^3-a_0^3)(1+3z^2+2z^3)/(2z)$ gives $S_0$. Continuity and the mean value theorem prove the sign rule. This comparison takes the separation limit at each fixed triple first.

\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$r$ & $g$ & $G$ & $\mathcal H_1(0)$ & $\mathcal H_2(0)$ & $\theta_c$\\\midrule
4&8&1000&0.154764109&0.154872251&$-0.975328$\\
20&104&10000&0.299553858&0.299497557&$1.532399$\\\bottomrule
\end{tabular}
\end{center}
Here $z=1,2$ and $a_0=4/5,141/251$, respectively. The first example selects the endpoint fit and the second selects the zero-displacement fit in the limit. The statement concerns the limit of the scaled center, not exact equality to the limiting center at positive separation.

\paragraph{Checks.}
The program \texttt{selection.py} evaluates both initial ties using 480-bit ball arithmetic with $\kappa=h$. It checks $a_0<a<1$, the strict upper comparisons and the signs of the gain differences. It uses the construction of Appendix A with $\xi=10^{-4}$ and $\tau=10^{-6}$, stopping on the right at the first hit of $G$. It also evaluates the original fitted residual at the two predicted contact controls for $s=10^{-18},10^{-24}$ with $\zeta=0$. These pointwise trials check the local coefficients. The minimization over the full observation window is justified by the proof above. Appendix~\ref{app:unique} treats uniqueness without an explicit separation threshold.

\newpage
\section{Equal gains and exterior contact}\label{app:second}
We now allow $G=g$. Keep the fixed background, the two isolated fits, the strict auxiliary inequalities $R>L$, $V>L$ and the candidate balls of Appendix C. We require
\[
 \Phi_t(d,t_1)=0,\qquad \Phi_{tt}(d,t_1)<0,\qquad \Phi_t(d,T)>0 .
\]
These follow at the distinct ties constructed in Section 3: the first contact is on the increasing part of $d_s$, and the other must occur after the second stationary point. The case $t_1=0$ is interior to $[-T,T]$. All limits in this appendix hold with the sensitivities fixed.

Use $\varepsilon=s^{1/3}$ and replace the input load in Appendix C by $Q+\varepsilon\theta+\varepsilon^2\eta$, keeping $\beta^2=2\kappa A s^3/h$ exactly. For a variable scaled tolerance $u$ and center $k=ut$, define
\[
 W=1-u(1+t),\quad C=A+Q+u(gt-1),\quad b=C/W-A,\quad
 P_1=\theta-3(Kb^2)^{1/3}.
\]
These are local functions of $(u,t)$ near each tie. In particular $b(d,t_i)=b_i>0$. The symbol $b$ here is distinct from the unscaled displacement in Appendix A. With $p=(K/b)^{1/3}$ and $\lambda_0=2\kappa A/h$, put
\begin{align*}
 P_2={}&\eta+3Ap^2+\frac{3Q\lambda_0^2}{16p^4}
 -\frac{\theta\lambda_0}{4p^2}
 -\frac{2p}{W}\left(2Ap+\theta-\frac{K}{p^2}\right)
 +\frac{Cp^2}{W^2}.
\end{align*}
The unperturbed load function $\Phi$ is as in Appendix C. Evaluate the following expressions at $(d,t_i)$, with $J_i=\Phi_u$:
\begin{align*}
 a_i'&=P_1/J_i=-\mathcal H_i(\theta),\\
 I_1&=-\frac{(\Phi_{ut}a_1'-(P_1)_t)^2}{2\Phi_{tt}},\qquad
 I_2=\Phi_t\,\frac{\Lambda}{Gd},\\
 c_i'&=\frac{P_2+(P_1)_u a_i'-\tfrac12\Phi_{uu}(a_i')^2-I_i}{J_i}.
\end{align*}
Primes on $a_i',c_i'$ label coefficients. The nonnegative exterior correction $\Lambda$ is defined on the next page.

\begin{theorem}\label{second}
Uniformly on compact sets of $(\theta,\eta)$,
\[
 m_{s,i}=sd+s^{4/3}a_i'+s^{5/3}c_i'+o(s^{5/3}).
\]
The smaller pair $(a_i',c_i')$ in lexicographic order selects the limiting fit whenever the pairs differ. If $J_1\ne J_2$, coexistence is possible at scaled input loads
\[
 Q+\varepsilon\theta_c+\varepsilon^2(\eta_c+o(1)),\qquad
 \eta_c=-\frac{c_2'(\theta_c,0)-c_1'(\theta_c,0)}{1/J_2-1/J_1}.
\]
\end{theorem}

\newpage
\subsection{The exterior contact}
Write $S(x)$ for the exterior sensitivity on the right when $L_0(c)=\xi+x$, so
\[
 S(x)=\frac{hH_0'(\xi+x)}{H_0(\xi+x)F_0''(\xi+x)},\quad
 S(0+)=g .
\]
Set $k_2=d/G$ and $B_2=L(d,T)$. If the supremum $G$ occurs at any fixed exterior control, put $\Lambda=0$. This includes every $G>g$. Otherwise $G=g$, $\chi=-S'(0+)\ge0$, and we set
\[
 \Lambda=\inf_{p>0}\left(\chi k_2p+\frac{B_2-A}{p^2}\right)
 =3\left(\frac{(\chi k_2)^2(B_2-A)}4\right)^{1/3}.
\]
In particular a zero derivative gives zero correction. For scaled candidates $(k,B)\to(k_2,B_2)$ and scaled tolerance $u\to d$, the necessary exterior bound is
\begin{equation}\label{tail}
 Gk\le u+\varepsilon^2\Lambda+o(\varepsilon^2).
\end{equation}
Conversely this condition suffices up to $o(\varepsilon^2)$ in scaled error for sequences approaching an exterior control or escaping outwards through the right endpoint. For the first fit those limits have strict slack.

\paragraph{Derivation.}
At fixed exterior limits the expansion in Appendix C has remainder $O(s)$. The only new case is the right tail with $x\to0$, $x/s\to\infty$ and $G=g$. The sharp exterior response has this scale when $v_s\to+\infty$ at $c_+$ by the nonzero derivative of its inverse control. Along such sequences the scaled absolute difference is
\begin{equation}\label{outer}
 k S(x)-(B-A+o(1))\frac{s^2}{x^2}+O(s).
\end{equation}
To see the sign, evaluate both residuals at the sharp solution. Translating the fitted linear term contributes $-hcb_{\rm fit}$ with $b_{\rm fit}=sk$. The target translation contributes $O(s^2)$. The two slope corrections in the residuals are respectively $(1+c(\xi+x))\kappa s^3/x^2$ times $B+o(1)$ and $A+o(1)$. The value corrections are $O(s^3/x)$. Both locations are within $O(s)$ of the sharp solution by the curvature bound. Evaluating the perturbations at the displaced points leaves the same leading slope terms since $s/x\to0$. Taylor expansion of the sharp residual costs $O(s^2)$ before division by $s$. Subtracting the locations in target-minus-fit order gives \eqref{outer}, positive in the limit.

For $\chi>0$ the loss from $Gk$ is $(\chi k_2+o(1))x+(B_2-A+o(1))s^2/x^2+O(s)$. Its minimum scale is $x=\varepsilon^2p$. The lower estimate follows by minimizing the two positive terms, and a fixed minimizing $p$ realizes it. If $\chi=0$, use $S(x)\le G$ for the upper error estimate and then take arbitrarily large fixed $p$ for the reverse estimate. If an exterior maximizer also exists, its fixed-control test already forces zero allowance, while the tail cannot increase the error at this order. This proves \eqref{tail}.

\newpage
\subsection{Elimination to second order}
In the right test of Appendix C take $\ell=1-\varepsilon p$ and divide by $W^2$. The rounded jump now has expansion
\[
 Q+\varepsilon(\theta-K/p^2)+\varepsilon^2
 \left(\eta+\frac{3Q\lambda_0^2}{16p^4}
 -\frac{\theta\lambda_0}{4p^2}\right)+O(\varepsilon^3).
\]
Multiply the full bracket, including $A/\ell^2+u(gt-1)$, by $(1-\varepsilon p/W)^2$. The constant term is $C$, and the coefficient of $\varepsilon$ is $\theta-2bp-K/p^2$. Appendix C localizes $p$ to a compact positive interval uniformly as the fit approaches the tie. The strict maximizer of this coefficient is $(K/b)^{1/3}$. The maximizing argument of the full expression tends to this value, so the second coefficient can be evaluated there: evaluating at the leading maximizer gives the lower bound, and dropping the nonpositive loss in the first coefficient gives the upper bound. The result is $C+\varepsilon P_1+\varepsilon^2P_2+o(\varepsilon^2)$.

The left upper test has error $O(s)=o(\varepsilon^2)$. Adding the opposing width inequalities with weights $(1,1)$ therefore gives the necessary test
\[
 \Psi(u,t):=\Phi(u,t)-Q-\varepsilon P_1(u,t)-\varepsilon^2P_2(u,t)
 \ \ge\ -o(\varepsilon^2).
\]
For recovery take $B=L_{u,ut}$. Positive slack of fixed order $\varepsilon^2$ in this test, together with \eqref{tail} at the endpoint fit, suffices up to $o(\varepsilon^2)$ scaled location error. Indeed the two local residuals have slopes bounded away from zero. All other control subsequences have strict limiting slack or satisfy the exterior estimate. The finite endpoint classification in Appendix C is unchanged. This argument also extends its first-order result to $G=g$.

\paragraph{Maximization over the center.}
For comparisons take $u=d+\varepsilon a_i'+\varepsilon^2 c$ with bounded $c$. At the first fit the strict interior maximum of $\Psi$ in a small fixed neighborhood is at
\[
 t=t_1-\varepsilon\frac{\Phi_{ut}a_1'-(P_1)_t}{\Phi_{tt}}+O(\varepsilon^2)
\]
by the implicit function theorem. Its improvement over $\Psi(u,t_1)$ is $\varepsilon^2 I_1+o(\varepsilon^2)$. At the second fit $\Psi_t>0$ locally. Equation \eqref{tail} allows $t$ up to $T+\varepsilon^2\Lambda/(Gd)+o(\varepsilon^2)$ and this upper value without the remainder is admissible to the stated accuracy. Thus the improvement is $\varepsilon^2 I_2+o(\varepsilon^2)$. The ratio $t=k/u$ here describes a finite fit. The original hard bound $|t|\le T$ is a limiting constraint on these fits.

\newpage
\subsection{Optimality and examples}
At either comparison tolerance the resulting maximal test equals
\[
 \varepsilon^2\left[J_i c+\tfrac12\Phi_{uu}(a_i')^2
 -(P_1)_u a_i'-P_2+I_i\right]+o(\varepsilon^2)
 =\varepsilon^2 J_i(c-c_i')+o(\varepsilon^2).
\]
For $c=c_i'+\zeta$, $\zeta>0$, the recovery just given proves the upper estimate. For $c=c_i'-\zeta$, even a fit with smaller error would be feasible at the comparison tolerance. Its ratio $t$ is taken using that tolerance. A sequence of such fits converges to the ball center by compactness and Appendix B. The necessary test then contradicts the strictly negative comparison value. This proves both estimates without assuming a convergence rate for the optimizers. Applying the argument along convergent parameter subsequences proves uniformity. The smaller pair selects by the same compactness argument. At $\theta=\theta_c$ the second coefficients have slopes $1/J_i$ in $\eta$. The continuous difference of the two ball minima changes sign across $\eta_c$ and has a zero tending to it, as in Theorem~\ref{selection}. This proves Theorem~\ref{second}. \hfill$\square$

\paragraph{Examples at equal first corrections.}
Use the two initial ties in Appendix C and a third with $r=4$, $g=G=8$. For the third take the background in Appendix A with $\xi=\tau=1/100$ and end the right window within the initial strictly decreasing segment. Then $\kappa=h$ and $\chi=g^2-h=62$. The first contact is at zero. The second has $\Lambda/(Gd)\simeq1.32522639$. All rows use $\theta=\theta_c$, $\eta=0$.
\begin{center}
\small
\begin{tabular}{rrrrrrr}
\toprule
$r$ & $g$ & $G$ & $a_1'=a_2'$ & $c_1'$ & $c_2'$ & $\eta_c$\\\midrule
4&8&1000&$-0.317319$&0.304953&0.305121&1.512316\\
20&104&10000&$-0.246713$&0.162396&0.162569&4.717799\\
4&8&8&$-0.296306$&0.314824&0.330378&1.394308\\\bottomrule
\end{tabular}
\end{center}
All three select the first fit under this tuning. The zero limiting displacement does not preclude an order-$\varepsilon$ drift in the scaled ratio. The program \texttt{second.py} verifies the strict comparisons and signs with 480-bit ball arithmetic. It also evaluates the unexpanded location error at the two local contacts for both branches and at the exterior trial for the boundary branch, at $s=10^{-27},10^{-36}$. These are contact tests, not a discretization of the supremum. Uniqueness requires a separate slope argument. If the second coefficients also agree at a prescribed tuning, the expansion alone does not decide selection.

\newpage
\section{A unique local coexistence load}\label{app:unique}
The expansion in Appendix D locates a crossing. A small oscillatory remainder could in principle generate many crossings. We prove uniqueness using the slopes of the exact finite errors, without differentiating any asymptotic remainder of a minimized value.

Retain the hypotheses of Appendix D. Vary the scaled input load $q_0$ in a neighborhood of $Q$ by setting $\omega=\kappa s q_0/(2h)$, with $\beta^2=2\kappa A s^3/h$. Write $p=(k,B)$ for a scaled fit and
\[
 E_s(p,q_0)=s^{-1}D_s(sk,\sqrt{2\kappa s^3 B/h}),\qquad
 M_{s,i}(q_0)=\min_{p\in K_i} E_s(p,q_0).
\]
Here $D_s$ uses the indicated input load, and $K_i$ are the two fixed closed balls of Appendix C. Write $p_i=(dt_i,L(d,t_i))$ for their centers, and $\gamma_i=1/J_i$.

\begin{theorem}\label{unique}
We have $\gamma_1>\gamma_2>0$. For each $\tau>0$ there are $\rho>0$ and $s_0>0$ such that for $0<s<s_0$ and $Q-\rho\le q_a<q_b\le Q+\rho$,
\begin{equation}\label{secants}
 \left|\frac{M_{s,i}(q_b)-M_{s,i}(q_a)}{q_b-q_a}-\gamma_i\right|\le\tau,
 \qquad i=1,2.
\end{equation}
For sufficiently small fixed $\rho$ and all sufficiently small $s>0$, the two balls contain simultaneous global minimizers at exactly one load in this interval. That load is continuous in $s$ and satisfies
\[
 q_c(s)=Q+s^{1/3}\theta_c+s^{2/3}\eta_c+o(s^{2/3}).
\]
Below it only the first ball can contain a global minimizer, and above it only the second can. This conclusion permits multiple minimizing fits inside a ball.
\end{theorem}

\paragraph{Strict separation of slopes.}
Use $q(t;u)$ for the function in Section 3 at tolerance $u$. Since $\Phi(u,t)=u q(t;u)$, the tie identity yields
\[
 J_2-J_1=d\int_{t_1}^{t_2} q_{tu}(t;d)\,dt>0 .
\]
Indeed $q_t=3f'y^2+2y^3-g$ and $y_u=(f+(1+t)a)/(1-u(1+t))^2>0$. Both $J_i$ are positive. Hence the denominator in each load correction in Appendices C and D is automatically nonzero for distinct ties of the stated kind.

\newpage
\subsection{One direction for all active controls}
Consider variations at unit speed in $q_0$ with the fit moving at the constant velocity
\[
 V_i=\gamma_i\bigl(t_i,\,3 f(t_i)(a+df(t_i))^2\bigr).
\]
We claim that as $(s,p,q_0)\to(0,p_i,Q)$ every active signed error has directional derivative tending to $\gamma_i$ along $(V_i,1)$. Here an active control attains the supremum defining $E_s$, and its sign is chosen to give a positive error. For $s>0$ all responses under consideration are smooth to first order since $B$ is bounded away from zero. By Theorem~\ref{thm:bridge}, the active values tend to $d>0$.

\paragraph{Finite endpoint coordinates.}
Extract a subsequence of active controls. The contact analysis of Appendix C allows only the left upper contact at
$\ell_i=a[(1+t_i)/(1+rt_i)]^{1/3}$ or the right lower contact at $\ell=1$ with full jump $Q$. These controls lie in the interior of $I$ for small $s$. At an active point the derivative of its signed error with respect to control is zero. Thus its directional derivative is unchanged if we move the control to hold the scaled target position $\ell$ fixed. This avoids differentiating through the rapidly varying inverse at the weak component.

Let $u$ now denote the positive signed error at this control. The fitted outward coordinate is $\ell+u$ on the left and $\ell-u$ on the right. Substitution into the fitted residual, multiplied by the squared distance to the fitted center in scaled units, gives
\begin{align*}
 B&=(\ell+u+k)^2(A/\ell^2+rk+u)+O(s) &&\text{on the left},\\
 B&=(\ell-u-k)^2(A/\ell^2+gk-u+q_0 j_s(\ell))+O(s)
 &&\text{on the right},
\end{align*}
where $j_s$ is the jump fraction $J_s/q_0$ of Appendix C. These remainders are $O(s)$ also after one partial derivative in $u,k,B,q_0$ at fixed $\ell$. To verify this, use the exact inverse control $H_2'/(H_2-XH_2')$. Its denominator stays positive and its $q_0$ derivative is $O(s)$, since the target slope is affine in $q_0$ with coefficient $O(s)$ and the value coefficient is $O(s^2)$. The weak slope fraction is retained exactly and is independent of $q_0$. The main and fitted normalized distances stay bounded away from zero, so the Taylor expansions of their rounded slopes have bounded differentiated remainders. The background residual expanded in scaled location has the same property by $C^3$ regularity. No derivative in $\ell$ of a remainder is needed.

The upper bound increases strictly in $u$ near contact, with derivative bounded away from zero. The corresponding right expression decreases strictly, since its bracket and distance are positive there. Consequently either relation determines the limiting directional derivative of $u$.

\newpage
\paragraph{Matching both dual bounds.}
Test $\dot u=\gamma_i$, $\dot k=t_i\gamma_i$, $\dot B=(V_i)_2$ and $\dot q_0=1$. The left relation holds to first order because $\ell_i$ minimizes the upper bound and its value along $k=ut_i$ is $L(u,t_i)$. For the right relation $j_s(\ell)\to1$ by the full-jump condition. Use the exact identity
\[
 L(u,t_i)-(1-u(1+t_i))^2(A+q_0+gut_i-u)
 =(1-u(1+t_i))^2(\Phi(u,t_i)-q_0).
\]
At the tie the right side has derivative zero since $J_i\gamma_i=1$. The same velocity therefore satisfies both limiting width relations. Their nonzero $u$ derivatives prove the claimed limit at each finite contact.

\paragraph{Exterior controls, including a plateau endpoint.}
Only fit 2 can have such an active limit. Its $k$ is positive. Let $\sigma$ be the side and $S(c)=hc/[(1+cL_0(c))F_0''(L_0(c))]$ the sharp exterior sensitivity. At an active exterior limit $S(c)\to G$. This includes sequences escaping outwards with $v_s\to+\infty$ at $c_+$ if $G=g$. In every case the distances of both responses from $\xi$, divided by $s$, diverge. Inward tails and plateau interiors have strict slack.

For a parameter $\lambda$ and fixed control, the location derivative for either smooth response $X$ is exactly
\[
 X_\lambda=\frac{c H_\lambda/(1+cX)-H'_\lambda}{H''}.
\]
Write $x=|X-\xi|$ at each response. The rounded terms contribute $O(s^3/x^3)=o(1)$ to $H''$. For the fitted component the $k$ derivative of its value divided by $s$ is $-\sigma h+o(1)$, while the corresponding slope derivative divided by $s$ is $O(s^3/x^3)$. For the $B$ derivative the two bounds after division by $s$ are $O(s^2/x)$ and $O(s^2/x^2)$. The target $q_0$ derivative divided by $s$ has value $O(s)$ and slope $o(1)$ because both component slopes have the same limit. It follows that the scaled fitted location has $k$ derivative $-\sigma S(c)+o(1)$, and the other scaled derivatives vanish. The sign of target minus fit is $\sigma$. Hence the active absolute error has directional derivative
\[
 S(c)t_2\gamma_2+o(1)\longrightarrow\gamma_2 .
\]
Neither uniqueness of an exterior maximizing control nor a strictly negative sensitivity derivative at the endpoint is needed. The estimates hold along every active sequence for the fixed background. They do not assert uniformity over varying backgrounds.

\newpage
\subsection{From active slopes to finite secants}
The sequential argument proves the following uniform statement for any prescribed $\tau>0$. For all sufficiently small positive $s$ and sufficiently small neighborhoods of $(p_i,Q)$, every active directional derivative along $(V_i,1)$ lies in $[\gamma_i-\tau,\gamma_i+\tau]$. Otherwise a violating sequence would contradict one of the contact limits just proved.

For fixed $s>0$ restrict $E_s$ to a line segment of this direction inside the neighborhood. This is the maximum of a compact family of continuously differentiable functions, using both signs and all controls in $I$. The segment maximum is Lipschitz in its line parameter since the derivatives are bounded for this fixed $s$. At any differentiability point its derivative equals that of each active member: their difference has a local minimum of zero. Integrating the derivative gives the two secant bounds along the segment. This step does not assume that the active control varies smoothly.

The minimizers in $K_i$ converge to $p_i$ whenever $s\downarrow0$ and $q_0\to Q$. Indeed a converging subsequence has limiting value at most $d$ by comparison with $p_i$, and Appendix B excludes every other point of the ball. The same compactness argument for unrestricted minimizers confines them to the union of the two balls. Shrink $\rho,s_0$ so the local minimizers lie in the inner half of the chosen neighborhoods and $2\rho\|V_i\|$ is smaller than the remaining radius. Transport a minimizer at $q_a$ forward by $(q_b-q_a)V_i$ to get the upper bound in \eqref{secants}. Transport a minimizer at $q_b$ backwards to get the lower bound.

Choose $\tau<(\gamma_1-\gamma_2)/2$. Then $M_{s,1}-M_{s,2}$ is strictly increasing, with every secant slope at least $c_*=\gamma_1-\gamma_2-2\tau>0$. Theorem~\ref{second} supplies a crossing in the interval. Strict increase proves uniqueness and the stated selection on either side. Continuity of the ball minima for $s>0$ and the slope bound imply continuity of the crossing. This proves Theorem~\ref{unique}. \hfill$\square$

\paragraph{Conditioning.}
If the absolute gap in scaled minima at a trial load is at most $e$, then $|q_0-q_c(s)|\le e/c_*$. For the three examples of Appendix D the limiting slope gaps $\gamma_1-\gamma_2$ are approximately $0.0001108772$, $0.0000367407$ and $0.01115546$, in that order. The second example therefore requires especially accurate values to resolve a small change of load. The file \texttt{slope.py}, called by \texttt{second.py}, differentiates the unexpanded residuals at the 26 trial contacts. These pointwise tests check the proposed velocity. The compact-neighborhood bounds follow from the proof and have no explicit numerical radius here.

\newpage
\section{An explicit small interval for one background}\label{app:radius}
We give an effective, very conservative radius. The purpose is to remove all unspecified smallness constants in one example. The radius is far too small for numerical work. The slope and load enclosures themselves have ordinary-sized coefficients.

Use the last example of Appendix D with $h=\kappa=2$, $m=6$, $\xi=\tau=1/100$ and the background of Appendix A. Fix
\[
 I=[25/6-10^{-6},200/23+10^{-6}],\qquad
 |b|\le10^{-9},\quad 0\le\rho\le10^{-9}.
\]
With input $q$ in place of $q_0$, use $\beta^2=2a^3s^3$ and $\omega=sq/2$. Split this rectangle into two closed parts by $b\le s/200$ and $b\ge s/200$. Let $U_i(q)$ be the minimum of $D_s/s$ on part $i$, in that order, and put $\Delta=U_1-U_2$. Set
\[
 R_*=2^{-2^{18\cdot 2^{128}}}.
\]
\begin{theorem}\label{explicit}
For $0<R\le R_*$ and $0<s\le R^3$, the load interval $[Q-R,Q+R]$ contains exactly one coexistence load between the two parts. No global minimizer lies on the dividing line. Throughout the interval
\[
 \Delta(q_b)-\Delta(q_a)\ge (q_b-q_a)/100\quad(q_b>q_a).
\]
Writing $w=s^{1/3}$, we have
\[
 1.39430\,w^2<q_c(s)-Q-\theta_c w<1.39431\,w^2.
\]
In particular $|q-q_c(s)|\le100|\Delta(q)|$ there.
\end{theorem}
\paragraph{Validity near zero.}
The file \texttt{radius.py} verifies the window assumptions. At $X=\xi\pm10^{-5}$ the residual points inward even at the corresponding extreme control, for $0<s\le10^{-12}$ and $0<q<1$. This suffices by monotonicity of the residual divided by $1+cX$. On the sharp exterior segments the left sensitivity is below 5 and the right logarithmic derivative in $X$ is below $-7$. Thus $G=g=8$. The sharp endpoint signs also follow by taking the zero perturbation.

The limiting centers have $k=0,d/8$ with $0.080<d<0.081$. As $(s,q)\to(0,Q)$ each part admits its own recovery fit and every part-minimizer has scaled error at most $d+o(1)$. Compactness in Appendix A and the two-fit characterization in Appendix B force convergence to its own center. Thus the two restricted minima agree locally with the two ball minima of Appendix E. The dividing line is excluded.

\newpage
The verified bounds from \texttt{second.py} are
\[
 \gamma_1-\gamma_2>0.011,\quad -0.961<\theta_c<-0.9609,\quad
 1.39430<\eta_c<1.39431 .
\]
Appendix E with $\tau$ there equal to $0.0004$ gives the asserted slope for all sufficiently small $R$. At the two trial loads $Q+\theta_c w+\alpha w^2$, $\alpha=1.39430,1.39431$, the signs of $\Delta$ are respectively negative and positive by the expansion and strict increase. Both trials lie inside the interval since $w\le R$. Continuity gives the conclusion. We next bound how far this argument is guaranteed to extend from zero.

\subsection{Polynomial tests with one free radius}
Consider three types of assertions for $0<R<10^{-5}$, universal in $0<w\le R$, with $s=w^3$. Test the secant inequality on the stated interval, exclusion of global minimizers on the dividing line throughout it, and the two strict trial signs (one formula per sign). All are true near zero by the preceding argument. We specify their sizes to make the degree bound reproducible.

Use algebraic constants selected by
\[
 512F^3=972,\quad a=1-2d,\quad Q=1-a^3,\quad
 (1-9d/8)^2=(a+dF)^3,\quad 0.080<d<0.081 .
\]
Here $F=f(1/8)$. After division by $d$ the last equality is quadratic with opposite signs at the endpoints, checked in \texttt{radius.py}. For $\theta_c$ introduce $Z_i,J_i,P_i$ for $i=1,2$ at $t_i=0,1/8$ with $f_i=1,F$, respectively. Impose
\begin{align*}
 (1-d(1+t_i))Z_i&=a+df_i,\\
 J_i&=1-8t_i+3f_i Z_i^2+2(1+t_i)Z_i^3,\\
 2P_i^3&=27a^3 Q(Z_i^3-a^3)^2,\qquad
 (J_1-J_2)\theta_c=J_1P_2-J_2P_1 .
\end{align*}
These equations encode the equal-gain condition. All constants are uniquely selected.

For fixed $s,q$, asserting that $u$ is a restricted minimum uses two tests. Some fit in the part has error at most $su$ at every control. Every fit there has error at least $su$ at some control. Compactness makes both tests exact. For the dividing line one can instead require that every fit on it has error strictly greater at some control than $s\min(U_1,U_2)$, splitting the minimum by cases.

\newpage
Each test uses two fit variables, one control, two responses, five nonnegative radicals (two background, three component) and one corner slope. A response is specified by $X>0$ and the residual equation after clearing positive radical denominators. At zero fitted radical use a slope in $[-1,1]$ for that norm. Use universal implication over valid response witnesses for an upper test and existential conjunction for a lower test. This encodes both signs of the location error, including the sharp corner.

At most four minimum values are used together, hence at most eight tests (five for the dividing line). Even with separate bound variables in each test, the four values, two loads, $s,w$, and eleven algebraic constants give at most $88+4+2+2+11<128$ quantified variables. Integer atoms after clearing denominators have degree at most 32 and coefficient absolute sum below $2^{32^3}$. Indeed the residuals use products of at most three radical denominators, with the nontrivial polynomial sizes checked in \texttt{radius.py}. The displayed constant equations and linear comparisons with products use only small rational coefficients. No substitution of algebraic constants is necessary.

\subsection{A projection bound}
Here are details of the elementary sign decomposition used for these estimates. Start with degree bound $D=32$ and coefficient absolute sum bound $2^{D^3}$. Project away one variable by retaining all coefficients, and all minors of Sylvester matrices for pairs of polynomials and for each polynomial with its derivative in that variable. Include all degree truncations to handle leading coefficients that vanish. A minor has size at most $2D$. By the product inequality for coefficient sums its base-two log norm is at most
\[
 \log_2((2D)!)+2D(D^3+\log_2 D)\le (2D^2)^3 .
\]
Thus $D'=2D^2$ works for degree and the same norm convention.

On a connected sign cell below, each polynomial is identically zero in the lifted variable or has fixed degree. For positive degrees the ranks fix all pairwise gcd degrees, including those with derivatives: the Sylvester kernel consists of multiples of the coprime quotient pair with multiplier degree below the gcd degree. Constant derivatives are immediate. Thus the number of distinct complex roots of each polynomial is fixed. Locally, disjoint disks around those roots retain their multiplicities by continuity of roots and none can split. Real roots remain real by conjugation. A shared root cannot separate since the pairwise gcd degree is fixed and locally no new coincidence can occur. The ordered real roots therefore give continuous sections of constant incidence. Sections and intervening strips are connected and sign invariant. Starting at the real line and lifting inductively, each quantifier has constant truth over the cell below, since every section and strip projects onto it.

After at most 128 projections $D\le 2^{6\cdot2^{128}-1}$. Removing zero powers of $R$ from any nonzero projected polynomial leaves a constant term of magnitude at least one. For $0<R\le R_*$ the remaining terms have sum of magnitudes at most $R_*2^{D^3}<1$. Thus no truth change occurs there. This proves Theorem~\ref{explicit} without constructing the decomposition. \hfill$\square$

\newpage
\section{A direct finite bound from the two width constraints}\label{app:direct}
We keep exactly the data, rectangle, partition and notation of Appendix F. We enlarge the uniqueness range independently of the projection estimate. We do not extend the narrow second-order enclosure of Theorem~\ref{explicit}.

\begin{theorem}\label{direct}
For every $0<s\le10^{-27}$ there is exactly one coexistence load between the two parts in $|q-Q|\le10^{-7}$. No global minimizer is on the dividing line in this interval. For any two loads $q_b>q_a$ there,
\[
 \Delta(q_b)-\Delta(q_a)\ge0.008(q_b-q_a),\qquad
 |q-q_c(s)|\le125|\Delta(q)|.
\]
In particular $|q_c(s)-Q|\le6.375\cdot10^{-8}$.
\end{theorem}
The proof below uses outward-rounded scalar inequalities from \texttt{direct.py}. We detail the reductions, including how the unbounded scaled control coordinate is handled. Throughout $A=a^3$, $Q=1-A$, $k=b/s$, $B=\rho^2/(2s^3)$. Write $D$ for a trial scaled error with $|D-d|\le4\cdot10^{-8}$.

\subsection{Comparisons at a prescribed target}
At target $X=\xi+\sigma s l$, $l\ge0$, compare the fit at $X'=X+\sigma s u$ with $u=\pm D$. Put $z=l+u-\sigma k$,
\[
 n_C(x)=\sqrt{x^2+2Cs},\quad P_C(x)=(1-x/n_C(x))/s,\quad
 j=(1-(l-\sigma)/n_A(l-\sigma))/2,
\]
\[
 T_0=(1-sq/2)P_A(l)+qj,\quad
 \lambda=H_2'(X)/(H_2(X)+\sigma suH_2'(X)).
\]
The sign of the outward fitted slope residual is the sign of
\[
 E=\bar C u+T_0-P_B(z)-\sigma\lambda W,
\]
where $\bar C$ averages $F_0''/2$ between $X,X'$ and
\begin{align*}
 W={}&n_B(z)-n_A(l)-(sq/2)(n_A(l-\sigma)-n_A(l))-u(1-sT_0)\\
 &+[F_0(X')-F_0(X)-\sigma suF_0'(X)]/(2s).
\end{align*}
Indeed subtract the target stationarity equation using $\lambda=c/(1+cX')$ and divide by $2s$ with sign $\sigma$. Feasibility requires $E\ge0$ at $+D$ and $E\le0$ at $-D$. At a sharp fitted corner take the appropriate one-sided slope. All prescribed targets with $.01\le l\le10^8$ are available: $H_2'/(H_2-XH_2')$ differs from $c_\sigma$ by less than $10^{-12}$, using $sl\le10^{-19}$ and $T_0<10^4$.

\newpage
\paragraph{Bounding the fit before expanding.}
At $l=1$ on both sides the upper test forces $z\ge0$. Indeed $|\lambda|<10$, $T_0<2$ and
$|W|\le |k|+\rho/s+1$ by the triangle inequality, so $sP_B(z)<10^{-6}$ from the rectangle bounds. Hence $|k|<1.1$. At the same tests $sP_B(z)\le 30s+10\rho$ and $z<2.2$. Thus
\[
 \rho^2\le2(5s^2+\rho^2)(30s+10\rho).
\]
First $\rho<s$ follows by contradiction using $\rho\le10^{-9}$, then $\rho^2\le480s^3$. We may use $B\le250$.

\paragraph{Error budgets.}
For $l,z\ge.01$, $B\le2$, $|k|\le1.1$, replace $E$ by
\[
 E_0=C_X u+g_X k+A/l^2+qj-B/z^2,\quad
 C_X=F_0''(X)/2,\quad g_X=H_0'(X)/H_0(X).
\]
The error is below $10^{-13}$, also in each partial derivative in $u,k,B,q$ at fixed $l$. Here and below only $X$ in the window of Appendix F is used. For clarity, the inequalities behind these budgets are
\[
 0\le n_C(x)-x\le Cs/x,\qquad
 0\le C/x^2-P_C(x)\le 3C^2s/(2x^4).
\]
The $x,C$ derivatives of the second difference are bounded in magnitude by $6C^2s/x^5,3Cs/x^4$ respectively, by differentiating $P_C$. In $W+\sigma k$, the norm corrections are bounded by $300s$, the weak norm difference by $sq/2$, the term $usT_0$ by $10^3s$ and the background remainder by $s$. First partials of this sum are below $10^5s$ using $|1-z/n_B(z)|\le Bs/z^2$. Also $|F_0'''|<10^3$, $H_2>.99$ here, $|H_2'-H_0'|\le2sT_0$ and $|H_2-H_0|<10^3s^2$. These give $|\lambda-g_X|<10^5s$ and the same bound for its $u,q$ partials. For $l\le10^8$ we can replace $(C_X,g_X)$ by $(1,g_\sigma)$ within a total budget $10^{-12}$, using $|g_X'|<100$. For the initial $B\le250$ the same value budget holds at $l=10^8$ and at $l,z\ge.7$ in this finite range by the displayed estimates.

At $l=10^8$ on the right the value error is in fact below $10^{-15}$ ($|C_X-1|\le10^{-16}$). Both tests give
$|k|\le D/8+10^{-14}$ since $B/z^2<3\cdot10^{-14}$. The left upper test at $l=1$ now gives $B<2$.

\newpage
\subsection{Eliminating the width}
Put $t=k/D$ and define the difference of the limiting upper and lower widths at load $Q$ by
\[
 W_0(D,t)=(a+Df(t))^3-(1-D(1+t))^2(1+D(8t-1)).
\]
The left upper test at $m=a[(1+t)/(1+4t)]^{1/3}$ gives $B\le L(D,t)+3\cdot10^{-12}$, where $L(D,t)=(a+Df(t))^3$. The right lower test at $l=1-10^{-9}$ gives
\[
 B\ge (1-D-k)^2(A+q+8k-D)-1.8\cdot10^{-9}.
\]
Indeed the derivative of $(l-D-k)^2(A/l^2+Q+8k-D)$ on this short interval is between 0 and 1.6, and $q(1-j)\le qAs/(2\cdot10^{-18})<1.3\cdot10^{-10}$. Replacing $Q$ by $q$ in the derivative costs less than $3\cdot10^{-7}$. Adding the two dual inequalities eliminates $B$.

The interval checks on $[-.125001,.125001]$ give $4<\partial_D W_0<7$. At $D=d$ the difference is zero at $0,T$, stationary at zero, strictly concave on $[-.004,.004]$ and increasing with derivative between $.003$ and $.006$ on $[.124,.125001]$. On the remaining two intervals it is below $-4\cdot10^{-7}$. The script uses 512 cells for the tolerance derivative, 256 and 64 for the local signs, and 2048 per remaining interval with the midpoint value plus a derivative enclosure times the half length. The exact zeros follow from the tie equations. Since $t\le T+10^{-14}/D$, the maximum on the allowed range at $d$ is below $10^{-15}$.

Consequently at $D=d-4\cdot10^{-8}$ no fit is feasible, even at the smallest load. At $q=Q$ the same holds at $D=d-5\cdot10^{-10}$. Throughout the tolerance band, any feasible fit must satisfy
\[
 t\in[-.004,.004]\ \text{or}\ t\in[.124,.125001],
 \qquad |B-L(D,t)|<5\cdot10^{-7}.
\]
Indeed the total allowance is at most $7(4\cdot10^{-8})+10^{-7}+1.81\cdot10^{-9}$. These intervals separate the two parts strictly, and $.775<B<.829$.

\paragraph{Small distances.}
For these boxes, at $+D$ with $l<.01$ we have $z>.069$, so $P_A(l)>5000$ dominates $P_B(z)<200$. At $-D$ with $z<.01$ and $l\ge.01$, $P_B(z)>7700$ dominates $P_A(l)<6000$. If also $l<.01$ then $z<-.05$ and $sP_B(z)>1.9$ while $sT_0\le1+s$. In these comparisons $|W|<1$ directly. All signs are strict.

\newpage
\subsection{Recovery and active tests}
For part $i$ try $k=dt_i$, $B=L(d,t_i)$ at $D=d+4\cdot10^{-8}$, or $D=d+10^{-11}$ at $q=Q$. These are in the candidate rectangle and the localized boxes (use the derivative of $L(D,k/D)$, bounded by 4 here). We verify feasibility and locate possible equalities for arbitrary minimizing fits in the same boxes.

\paragraph{Finite controls, $.01\le l\le100$, $z\ge.01$.}
Use the finite value budget above. On the left, the lower residual is strictly negative by $D-4k>.039$, $z<l$, $B>A$ and $qj<s$. At the upper test the recovery residual increases by at least $D-d$ from the nonnegative leading test at $d$ (omit $qj$). Any upper equality for a minimizer implies
\[
 (l+D+k)^2(A/l^2+D+4k)-L(D,t)
 \le 5\cdot10^{-7}+101^2\,10^{-12}.
\]
The left side has zero minimum at $m$ and second derivative at least $2(D+4k)>.156$. Thus $|l-m|<.0027$.

On the right the upper width exceeds $B$ by more than $.001$. For $l\le.99$ use $qj>.40$ and the unrestricted minimum with added load $.40$. For $l\ge.99$ omit the jump and use that the width increases from $.99$. Both comparisons are checked on the boxes. For the lower test with $l\ge1+10^{-12}$,
\[
 qj\,l^2\le qAs l^2/[2(l-1)^2]<.001.
\]
Since $8k-D\le8\cdot10^{-14}$ and $z<l$, the test is strictly slack. At smaller $l$ the full-jump lower width
$M(l)=(l-D-k)^2(A/l^2+q+8k-D)$ increases. Its value at $1+10^{-12}$ is below the recovery $B$ by more than $10^{-11}$, checked with the largest load in each recovery case.

At any right lower equality, $B\ge M(1)-1.8\cdot10^{-9}$ by the sample test. Also $M'(l)>.55$ for $.999998\le l\le1+10^{-12}$, using $l-D-k>.89$ and $q+8k-D>.32$. Hence $l>.999998$, and $j>.99999$ by subtracting $q(1-j)z^2$ from $M(l)$ (here $M'<3$). This uses only the two sample constraints and feasibility.

\paragraph{Exterior, $l>100$.}
Use $C_X>.999$, $g_X/C_X<5$ on the left and $7.99<g_X/C_X\le8$ on the right by Appendix F and $|g_X'|<100$. The upper tests, the left lower test and the first part's right lower test have slack greater than $.01$ by substitution. At the second recovery fit the right lower test is strict since $8k=d$, $D-d\ge10^{-11}$ and $A+qjl^2<B$. Only the second part can have an exterior equality.

\newpage
\subsection{Directional separation at finite spacing}
Recovery and exclusion give $|U_i-d|\le4\cdot10^{-8}$ and
$|\Delta(Q)|\le5.1\cdot10^{-10}$. At any restricted minimizer use the direction $(K,P)=V_i$ of Appendix E in the scaled fit, with unit load speed. In a finite active test the control is interior. As in Appendix E, stationarity permits holding $l$ fixed. Implicit differentiation of the left upper and right lower tests gives the respective derivatives of absolute scaled error, within $10^{-7}$, as
\[
 \frac{Pz-(4z^3+2B)K}{z^3+2B},\qquad
 \frac{jz^3+(8z^3-2B)K-Pz}{z^3+2B}.
\]
Indeed $E_{0,u}=1+2B/z^3\ge1$ and here $.8<z<1$, $|K|<.02$, $|P|<.51$. Use the differentiated budget and omit the left jump of size below $s$. On 128 cells per $t$ box, with the full tolerance and width allowances, \texttt{direct.py} bounds both expressions above $.1651$ for part 1 and below $.1569$ for part 2.

For the possible right exterior equality hold $c$ fixed. The absolute error is target minus fit. In the formula of Appendix E the target load derivative divided by $s$ has magnitude below $10^{-10}$: the two slope fractions differ by at most $2s/(l-1)^2$, and the norm difference is at most $s$ in original units. The negative fitted derivative divided by $s$ equals
\[
 \frac{\lambda(zK-sP)/n_B(z)-(2BK+zP)/n_B(z)^3}
 {F_0''(X')/2+2B/n_B(z)^3}.
\]
Here $z>99$, $K,P>0$ and $\lambda\le g_X+10^5s$. This gives a total upper bound $8K+.0002<.157$.

\paragraph{Passing to the minima.}
Each minimizing fit lies strictly inside its part and has positive width. For a fixed fit moved along the chosen direction, the right derivative of the maximum is the largest active derivative and the left derivative the smallest. Indeed take maximizing controls along an approaching sequence and pass to an active limit by compactness, using continuity of the derivatives at fixed $s$. A fixed active control supplies the reverse inequality.

Moving a part 1 minimizer backwards gives
$\liminf_{h\downarrow0}(U_1(q)-U_1(q-h))/h\ge.165$.
Moving a part 2 minimizer forwards gives
$\limsup_{h\downarrow0}(U_2(q+h)-U_2(q))/h\le.157$.
These bounds hold for secants by continuity: subtract a slightly smaller slope in the first case and minimize on a closed subinterval. The minimum must be at the left endpoint. With a slightly larger slope in the second case it must be at the right endpoint. Taking limits proves the gap bound. Since $.008\cdot10^{-7}>5.1\cdot10^{-10}$, the endpoint signs are opposite. This proves Theorem~\ref{direct}. \hfill$\square$

\newpage
\section{A finite enclosure after the first load correction}\label{app:moving}
We retain all data and notation of Appendix G. The corner in the target graph is rounded on a scale that moves with the separation. We now evaluate the lower width at a moving test and use the left upper width to cancel the unknown fitted width. This gives the sign of the error of the first-order load prediction throughout the enlarged range.

\begin{theorem}\label{moving}
For $0<s\le10^{-27}$, put $w=s^{1/3}$, $q_*=Q+\theta_c w$. The unique crossing of Theorem~\ref{direct} satisfies
\[
 .85w^2< q_c(s)-q_* <2.38w^2 .
\]
In particular $q_*<q_c(s)<Q$ and $|q_c(s)-Q|<.961w$.
\end{theorem}
These bounds use exact $Q,\theta_c$. With the decimal approximation of either constant fixed, roundoff can dominate the enclosure for small $s$.

\paragraph{Quantities used in the proof.}
For $t_i=0,T$ let $Z_i,J_i$ be as in Appendix F. Set
\[
 b_i=Z_i^3-A,\qquad p_i=(AQ/(2b_i))^{1/3},\qquad
 c_1=(\theta_c-3b_i p_i)/J_i .
\]
The last expression has the same value for both $i$ by equal gains, with $-.297<c_1<-.296$. Write $D_e=d+c_1 w+ew^2$. We will show
\begin{equation}\label{moving-bounds}
 D_{.313}<U_1(q_*)\le D_{.317},\qquad
 D_{.329}<U_2(q_*)\le D_{.332}.
\end{equation}
All trial tolerances are in the band of Appendix G. For $p>0$, put $l=1-pw$, $n=\sqrt{p^2+2Aw}$ and define
\begin{align*}
 H_e(t,p,w)&=L(D_e,t)-(l-D_e(1+t))^2\\
 &\quad{}\times\left[A/l^2+q_*\left(1-\frac{Aw}{n(p+n)}\right)+D_e(8t-1)\right].
\end{align*}
The factor multiplying $q_*$ is the exact jump fraction $j$. For any fixed $m$ used below $H_e(t_i+mw,p,0)$ evaluated at $w=0$ is zero. Its derivative along the path at zero is
\[
 (1-d(1+t_i))^2 b_i\,(p-p_i)^2(2p+p_i)/p^2
\]
when $m=0$ or $i=1$. Indeed the first variation from $t$ then vanishes. The remaining factor after division by the squared distance is $J_i c_1-\theta_c+2b_i p+AQ/(2p^2)$, which factors as stated.

\newpage
\subsection{Necessary tests at a moving location}
We record the error margins used when powers of $w$ replace fixed tolerances. For the boxes of Appendix G and $l,z\ge.5$,
\[
 |E-E_0|\le1000s .
\]
For $l\le2$ the same bound holds with $C_X,g_X$ replaced by $1,g_\sigma$. Indeed $T_0<3$, $|W+\sigma k|<5s$, $|\lambda-g_X|<20s$ and the two slope approximation errors sum to less than $30s$ by the norm inequalities in Appendix G. The variation of $F_0''/2$ is bounded by 500 times distance and that of $g_X$ by 100 times distance. Thus the left test at its minimizing location and the right test at $p_i$ give
\[
 H_e(t,p_i,w)\ge-5000s
\]
for a feasible fit at $D_e$: the two squared distances are each below 2 and the omitted left jump costs less than $s$.

For part 2 also test $l=1/w$ on the right. This target is available since $sl=w^2\le10^{-18}$, so the inverse control is within $10^{-12}$ of $c_+$. There $C_X\le1$, $g_X\ge8-63w^2$ by $g_X'=F_0''/H_0-g_X^2$ on the right and its bounds on this short segment. Since $k<.0101$ and $B/z^2-A/l^2\le .24w^2$, the lower residual gives
\[
 8D_e(t-T)\le (63\cdot.0101+.24)w^2+1000s,\qquad
 t\le T+1.5w^2 .
\]

\paragraph{Exclusion below the two bounds.}
The script \texttt{moving.py} uses interval series through degree two. A second coefficient at an interval base point encloses half the second derivative there. With $p=p_i$, $t=t_i$ the constant and linear terms vanish exactly. For $e=.313$ in part 1 and $.329$ in part 2 the second coefficients on $0\le w\le10^{-9}$ are below $-.0641$ and $-.0126$, respectively.

In part 1, $|\partial_t H_e(0,p_1,w)|\le .098w$ by the mixed derivative bound, obtained by subtracting the two pure quadratic coefficients from the diagonal coefficient. On $|t|\le.004$ the half second derivative in $t$ is below $-.0375$, and on $|t|\le10^{-5}$ below $-.043$. Outside the smaller interval the linear gain cannot offset the quadratic loss. Inside, completing the square gives a gain at most $.098^2w^2/(4\cdot.043)<.056w^2$. In part 2 the $t$ derivative lies in $(.003,.0041)$ on the entire box. Its gain is therefore at most $.00615w^2$. Both resulting upper bounds contradict $H_e\ge-5000s$. This proves the strict lower bounds in \eqref{moving-bounds}.

\newpage
\subsection{Sufficient tests for the two trial fits}
Use $(e,m)=(.317,1.12)$ and $(.332,0)$, respectively. At $D=D_e$ take
\[
 t=t_i+mw,\quad k=Dt,\quad B=L(D,t)-10^4s .
\]
These choices are in their respective boxes. The strict comparisons of Appendix G for small distances, the left lower and right upper tests and the exterior tests other than the right lower still apply. For the left upper test with $.5\le l\le2$, the width reduction exceeds the error budget times $z^2$ since $z<2.1$. Outside this segment up to $l=100$ use the curvature lower bound $.156$ from Appendix G and the minimizing location in $(.75,.85)$, giving width slack above $.004$.

For the exterior right lower test in part 2 the leading residual is at most
\[
 -C_X k(8-g_X/C_X)-.18/l^2 .
\]
Indeed $B-A-q_*jl^2>.18$ for this trial. Up to $l=10^4$ the second term suffices. For larger $l$, Appendix F gives $(\log(g_X/C_X))'<-7$, hence $8-g_X/C_X\ge50sl$ by integration using $g_X/C_X>7.99$. This absorbs $1000s$ since $k>.01$. For $1+10^{-12}\le l\le100$ use Appendix G directly.

\paragraph{Right lower width near the break.}
Let $M(l)$ be the full-jump width of Appendix G at $q_*$ and the current trial. At zero $M(1)-L=0$, and its derivative along the trial is below $.8$ on the full $w$ interval by interval evaluation. Hence $M(1)-L\le.8w$. For $l\le1-4w$ with $z\ge.01$, monotonicity of $M$ and $M'>.55$ near 1 give $M(l)-L\le-1.4w$. For $l<.7$ the same integration over $[.7,1]$ gives a fixed margin (already the last $10^{-6}$ suffices), so the fixed residual budget applies. Otherwise $z>.5$ and the $1000s$ budget suffices.

For $1-.2w\le l\le1$, the missing jump reduces the width by at least
\[
 .40\cdot.89^2 Aw/[2(.04+2Aw)]>2w.
\]
For $1\le l\le1+10^{-12}$ at least half the jump is missing, dominating both $.8w$ and the increase of $M$ (at most $3\cdot10^{-12}$). In all these comparisons the width reduction $10^4s$ is covered by the stated margins.

\newpage
\paragraph{The remaining interval.}
For $.2\le p\le4$ write $h_1(p)$ for the nonnegative factored derivative above. For each interval of $p$, let $h_2$ be an interval enclosing the quadratic Taylor coefficient along the path at every base point $0\le w\le10^{-9}$. The script verifies one of
\[
 h_2>.001,\qquad h_1+10^{-9}(h_2-.001)>0
\]
on each cell. In the second test linear interpolation between zero and $10^{-9}$ for the affine bound $h_1+w(h_2-.001)$ gives nonnegativity throughout. Taylor's theorem thus yields
\[
 H_e(t_i+mw,p,w)\ge.001w^2 .
\]
This exceeds $10^4s+1000sz^2$ since $z<1$ and $w\le10^{-9}$. The two fits are feasible, completing \eqref{moving-bounds}. Starting from 128 equal intervals, bisection gives 142 and 143 terminal intervals. Only $p$ is subdivided in this test. The full range of $w$ is used in every second derivative enclosure.

\subsection{From the error gap to the load}
For the reverse conditioning inequality we use the opposite ends of the same derivative intervals in Appendix G. The additional tests in \texttt{direct.py} bound the finite expressions below $.16799$ in part 1 and above $.1541$ in part 2, before the $10^{-7}$ error allowance. In the part 2 exterior formula, $K>.0194$, $P<.51$, $\lambda>7.98$, $z>99$, $z/n_B(z)>.99999$, and the denominator is at most $1.00001$. Even subtracting the target derivative allowance gives a derivative above $.154$. Thus transporting a part 1 minimizer forwards gives an upper secant bound $.168$, and transporting a part 2 minimizer backwards gives a lower bound $.154$, by the argument of Appendix G. Consequently
\[
 .008\le\frac{\Delta(q_b)-\Delta(q_a)}{q_b-q_a}\le.014
 \qquad(Q-10^{-7}\le q_a<q_b\le Q+10^{-7}).
\]
By \eqref{moving-bounds}, $.012w^2\le-\Delta(q_*)\le.019w^2$. The crossing lies to the right of $q_*$ and its distance is between $(.012/.014)w^2$ and $(.019/.008)w^2$. This proves Theorem~\ref{moving}. \hfill$\square$

\paragraph{Scope.}
At $s=10^{-27}$ the interval about the corrected prediction has width $1.53\cdot10^{-18}$, and at $s=10^{-36}$ it has width $1.53\cdot10^{-24}$. These are widths in the scaled load. The coefficient interval in Appendix F remains sharper on its much smaller domain. The present proof uses the fixed example throughout.

\newpage
\section{A uniform remainder after two load corrections}\label{app:quad}
The second variation of the width difference and the loss at the exterior contact give a much shorter interval than Appendix H. We retain its fixed data and write $w=s^{1/3}$.

\begin{theorem}\label{quad}
For $0<s\le10^{-27}$ the crossing of Theorem~\ref{direct} satisfies
\[
 \left|q_c(s)-Q-\theta_c w-\eta_c w^2\right|\le750s,\qquad
 1.39430761483<\eta_c<1.39430761485 .
\]
Thus the coefficient enclosure in Theorem~\ref{explicit} holds on this full range.
\end{theorem}

\paragraph{Choice of the comparison load.}
Write $\widehat q=Q+\theta_c w+\eta w^2$ and
$D=d+c_1w+e w^2+h_3w^3$. Use $H$ for the difference $H_e$ of Appendix H with these replacements for load and tolerance. We specify the coefficients by equalizing the two dual tests to second order. In the following definitions only, let $H^0$ denote $H$ with $e=\eta=h_3=0$. Put
\[
 m=-H^0_{tw}(0,p_1,0)/H^0_{tt}(0,p_1,0),\qquad
 B_2=L(d,T),\qquad
 P(y)=62dTy+(B_2-A)/y^2 .
\]
The positive minimizer $y_0$ of $P$ has $y_0^3=2(B_2-A)/(62dT)$. Put $r_2=P(y_0)/(8d)$. Write $\tau_1=mw,\ \tau_2=T+r_2w^2$ and
\[
 b_i'=-\frac{[w^2]H^0(\tau_i,p_i,w)}{(1-d(1+t_i))^2 J_i},
 \qquad
 \eta=\frac{b_2'-b_1'}{1/J_1-1/J_2},\qquad e=b_1'+\eta/J_1 .
\]
Here $[w^2]$ denotes a Taylor coefficient at zero. The change in the quadratic coefficient of $H$ is $(1-d(1+t_i))^2(J_i e-\eta)$. Thus both paths cancel the constant, linear and quadratic coefficients at their respective $p_i$. An added cubic displacement in $t$ preserves the cancellation. We have $m\simeq1.12245$, $r_2\simeq1.32523$ and $e\simeq.54720846$. The remainder proof itself identifies $\eta=\eta_c$ by uniqueness of the expansion in Appendix E.

We prove that each $U_i(\widehat q)$ lies between the tolerances with $h_3=-3$ and $h_3=3$. The load is within $10^{-7}$ of $Q$, so the gap bound of Appendix G then gives $|q_c-\widehat q|\le 125\cdot6s$.

\newpage
\subsection{Residual estimates at the finite and exterior tests}
Let $E$ denote the exact residual in Appendix G. At the finite tests write
$E_f=u+g_\sigma k+A/l^2+\widehat q j-B/z^2$. On the localized boxes of Appendix G we use
\[
\begin{array}{c|c|c}
 (\sigma,u)&l&|E-E_f|\\ \hline
 (-1,D)&[.72,.88]&<s\\
 (+1,-D)&[.99999,1.00001]&<4s
\end{array}
\]
Here is the interval calculation in \texttt{quadratic.py}. For $n=n_C(x)$ put
\[
 R_C(x)=\frac{C/x^2-P_C(x)}s
 =\frac{2C^2(n+2x)}{x^2n(n+x)^2}.
\]
Writing $g=g_\sigma$ locally, the quotient $(E-E_f)/s$ is
\[
 \frac{(\bar C-1)u}s-R_A(l)-\widehat q P_A(l)/2+R_B(z)
 + k\frac{\lambda-g}s-\sigma\lambda\frac{W+\sigma k}s .
\]
For the last term use $(n_C(x)-x)/s=2C/(n_C(x)+x)$ and the background Taylor term $u^2(1\pm10^{-20})/2$ in the quotient. To form $(\lambda-g)/s$, write $H_2'=g+sP'$ and $H_2+\sigma suH_2'=1+sV'$, giving $(P'-gV')/(1+sV')$. The background slope increment divided by $s$ is $2\sigma l(1\pm10^{-20})$, and the value increment divided by $s$ is $6\sigma l\pm10^{-20}$. These bounds and $|(\bar C-1)u/s|<10^{-18}$ follow from $F_0''/2=(1+10^4(X-\xi)^2)^{-3/2}$ along the segment. The script uses 128 cells per row and permits every $j\in[0,1]$ on the right.

In particular a feasible fit must satisfy $H(t,p_i,w)\ge-6s$. Use the left minimizing location, where $j<s$, and the indicated right sample, with both squared distances below one. Conversely for a trial we take $B=L(D,t)-2s$. This covers the left upper test throughout the first row. Outside that row the left upper width has fixed slack by the curvature bound in Appendix G, since its minimizing location is in $(.75,.85)$ and its half second derivative exceeds $.078$. For the right lower test in the second row $H>6s$ suffices wherever $l=1-pw$ with $p>0$.

\paragraph{Right exterior.}
For $l>100$ in the second box at $u=-D$, $|E-E_0|<20s$. Indeed $T_0<.001$, $|W+k|<.25s$, $|\lambda-g_X|<3s$ and $|(\bar C-C_X)u|<4s$ by the estimates of Appendix G. The two slope correction terms together cost less than $s$.

\newpage
\subsection{How far the second center can move}
At the lower tolerance we show that a feasible part 2 fit must have
$t\le T+r_2w^2+100s$. At the upper tolerance the trial
$t=T+r_2w^2-100s$ passes all exterior tests.

For necessity it suffices to consider $t\ge T$. The test $l=1/w$ in Appendix H still gives $t\le T+1.5w^2$: the jump was dropped and the tolerance is still in the same band. At these centers $|k-dT|\le .04w$ and $B\le B_2+2w$ by the left upper test. Indeed $|D-d|\le .31w$, $L_D<4$, $|L_t|<1$ here. For the upper trial the same center bound and $|B-B_2|\le2w$ follow directly.

Put $y=wl$. For $.4\le y\le3$, the comparison is
\[
 E\ \ge\ 8D(t-T)-P(y)w^2-50s
\]
for necessity, and with $\le$ and $+50s$ for the upper trial. To check the constants, $X-\xi=yw^2$ gives $|1-C_X|\le15000y^2w^4$ and
$|g_X-8+62yw^2|\le3000y^2w^4$ by differentiating $H_0'/H_0$. The $k$ replacement costs at most $62\cdot3\cdot.04s$. With $z=l-D-k$, the factor $(1-(D+k)w/y)^{-2}$ is between 1 and $1+.5w$. Thus the width contribution costs at most $3s/.4^2$ in the required direction. The curvature, sensitivity Taylor remainder and jump together cost less than $s$. Adding the exterior residual budget gives the displayed bound.

The target $y_0/w$ is available as in Appendix H since $.91<y_0<.92$. At this test $t>T+r_2w^2+100s$ would give $E>0$, since
$800D-8\cdot.31r_2>60$. Conversely $P(y)\ge P(y_0)$ gives $E<0$ for the upper trial throughout this band. If $y<.4$ and $l>100$, the negative width contribution has magnitude at least $.22/l^2$ after allowing for the jump, whereas $8D(t-T)<.87w^2$. If $y>3$, use $8-g_X/C_X\ge50sl$ from Appendix H and $C_X k>.0099$ to absorb the same displacement. The term $20s$ is covered in both cases. All other exterior signs have fixed slack.

\paragraph{Lower tolerance.}
Set $h_3=-3$. At $p=p_i$ use $t=mw$ or $t=T+r_2w^2+100s$ respectively. The cubic Taylor coefficients along the paths, evaluated over the whole base interval $0\le w\le10^{-9}$, are below $-10$. Hence $H<-10s$. In part 2 the $t$ derivative stays positive over the box, so the preceding upper limit on $t$ suffices. In part 1 the $t$ derivative along $mw$ vanishes to first order by the choice of $m$ and has magnitude at most $2.1w^2$. The half second derivative in $t$ is below $-.037$. Moving away from the path gains at most $2.1^2 w^4/(4\cdot.037)<30w^4$. This contradicts $H\ge-6s$ in both parts.

\newpage
\subsection{Upper tolerance and verification}
Take $h_3=3$ and $t=mw$ or $t=T+r_2w^2-100s$ respectively. The width is $L(D,t)-2s$. Both fits are inside the corresponding boxes and candidate rectangle. Write $G(p,w)=H(t,p,w)$ along either path. The interval checks give
\[
 G(p_i,w)>18s,\qquad |G_p(p_i,w)|\le4.3w^2,\qquad
 G_{pp}(p,w)/2\ge .48w\quad (.5\le p\le.8).
\]
Indeed the first bound uses the cubic coefficient after cancellation. For the second, the constant and linear terms of $G_p$ vanish by the factorization in Appendix H. For the third, $G_{pp}(p,0)=0$ and we integrate its $w$ derivative. Completing the square yields
\[
 G(p,w)\ge18s-\frac{4.3^2w^4}{4\cdot.48w}>8s .
\]
For $p\in[.2,.5]\cup[.8,4]$ the linear coefficient in Appendix H exceeds $.001$ by substitution of $.61<p_i<.67$ and $b_i>.4$. The quadratic coefficient over the base interval exceeds $-10^5$, giving $G>6s$ there as well.

For completeness, the remaining comparisons in Appendix H use only the following margins. The full-jump width at 1 exceeds $L$ by at most $.8w$ by the derivative check for each new path. For $l\le1-4w$ the loss is at least $2.2w$ near the break and is bounded below by a fixed positive constant for $l<.7$ with $z\ge.01$. For $1-.2w\le l\le1$ the missing jump costs more than $2w$, and for $1\le l\le1+10^{-12}$ at least half the jump is missing. For $1+10^{-12}\le l\le100$ we still have $8k-D<8\cdot10^{-14}$. These comparisons absorb the $2s$ width reduction and the applicable residual budgets exactly as in Appendix H. The small-distance tests and the right upper and left lower tests of Appendix G are strict on both boxes. This proves feasibility and finishes Theorem~\ref{quad}. \hfill$\square$

\paragraph{Reproduction.}
The file \texttt{quadratic.py} imports the earlier interval tests and raises the series length to four. All coefficients use 220-bit ball arithmetic. For a function of two increments the coefficient of $a^2b$ is obtained by subtracting the pure $b^3$ coefficient from half the difference of cubic coefficients along $(1,1)$ and $(1,-1)$. This checks the mixed derivatives without differencing nearby values. The $t$ checks use 256 cells per box and the $p$ checks use 128 per interval. The proof uses exact cancellations from the definitions, with interval arithmetic for inequalities. With exact prediction constants the load interval has width $1500s$. It is specific to the control window and background of Appendix F.

\newpage
\section{The sign and size of the third load correction}\label{app:cubic}
Continue with the single background of Appendix F. Write $\widehat q=Q+\theta_cw+\eta_c w^2$ as in Appendix I and $w=s^{1/3}$. The next coefficient depends on the original response residual as well as on the motion of the contact points.

\begin{theorem}\label{cubic}
For $0<s\le10^{-27}$,
\[
 |q_c(s)-\widehat q-\zeta_c s|\le 250000000\,w^4,\qquad
 -12.74318518157<\zeta_c<-12.74318518156 .
\]
In particular $12.49s<\widehat q-q_c(s)<13s$ throughout this interval.
\end{theorem}

\subsection{The finite width corrections}
Recall the outward residual $E$ of Appendix G and put $u=-\sigma D$. Define
\[
 C_\sigma=\frac{z^2}s\left[E-u-g_\sigma k-A/l^2
       -{\bf1}_{\sigma=+1}qj+B/z^2\right].
\]
Here $C_\sigma$ is a width correction, distinct from the background curvature $C_X$. For the left upper test the exact upper width is
$(l+D+k)^2(A/l^2+D+4k)+sC_-$. For the right lower test the exact lower width is $(l-D-k)^2(A/l^2+qj+8k-D)+sC_+$. These expressions may still depend on $B$. Their difference cancels the common width in the two inequalities.

Denote the limiting corrections at fit $i$ by $C_{-,i},C_{+,i}$. To compute them take $D=d$, $k=dt_i$, $B=L(d,t_i)$, $l=a[(1+t_i)/(1+4t_i)]^{1/3}$ on the left and $l=1$ on the right, $z=l+u-\sigma k$, $g=g_\sigma$. Set
\begin{align*}
 V&=A/l^2+Q{\bf1}_{\sigma=+1},\\
 \lambda_1&=2\sigma(l-V)-g(6\sigma l+2l+\sigma ug),\\
 W_1&=B/z-A/l-Q(|l-\sigma|-l)/2+uV+u^2/2.
\end{align*}
By the rationalization in Appendix I,
\[
 \frac{C_{\sigma,i}}{z^2}=
 \frac32(B^2/z^4-A^2/l^4)-\frac{QA}{2l^2}
 +k\lambda_1-\sigma gW_1+{\bf1}_{\sigma=-1}\frac{QA}{2(l+1)^2}.
\]
The last term retains the weak slope at the left contact. The right jump is kept exactly in the leading width.

\newpage
\subsection{Cubic motion at the exterior contact}
Use $P,y_0,r_2,B_2$ from Appendix I, $c=c_1$ and $\dot B=3f(T)(a+df(T))^2c$. Define
\begin{align*}
 F(y)&=8cr_2-62cTy-\dot B/y^2-2B_2d(1+T)/y^3\\
     &\qquad{}+64d^2T-4Q-4d^2,\qquad
 v=-F(y_0)/(8d).
\end{align*}
We obtain $v\simeq2.624893569$. Use $K=10^7$. In the comparisons below
$q=\widehat q+\zeta_c w^3$, $D=d+cw+ew^2+h w^3\pm10^6w^4$ with $|\zeta_c|<13$, $|h|<3$ as verified below. We claim that necessity gives
$t\le T+r_2w^2+vw^3+Kw^4$ and the corresponding trial with $-Kw^4$ satisfies the exterior constraint.

Indeed consider $T\le t\le T+1.5w^2$ as in Appendix I. For $y=wl\in[.4,3]$ compare $E$ with
\[
 8D(t-T)-P(y)w^2+(F(y)-8cr_2)w^3 .
\]
The residual is bounded below by this expression minus $10^6w^4$ for a feasible fit, and above by it plus $10^6w^4$ for the trial. Here are details of the budget.
\begin{itemize}
\item $k=dT+cTw+O(2w^2)$ and $B\le B_2+\dot B w+20w^2$ by the left upper test. The trial width differs from $L(D,t)$ by less than $2s$ and satisfies the corresponding two-sided bound. These estimates follow by expanding the cube in $L$ with $|L_t|<1$, $|D-d-cw|<w^2$. In this paragraph $O(M)$ denotes absolute error at most $M$.
\item $C_X=1+O(15000y^2w^4)$ and $g_X=8-62yw^2+O(3000y^2w^4)$. In $B/z^2$ the factor $(1-(D+k)w/y)^{-2}$ equals $1+2d(1+T)w/y+O(10w^2)$ by Taylor's formula. Thus the width error costs at most $1000w^4$ in the required direction.
\item In the exact residual $T_0\le5w^2$, $qj\le 5w^5$. We have $(W+k)/s=Q/2+d^2/2+O(20w)$ since $n_A(l-1)-n_A(l)=-1+O(10w^2)$ and both norm corrections divided by $s$ are below $3w$. Also $(\lambda-g_X)/s=64d+O(1000w)$ by the quotient in Appendix G: the target slope differs from the sharp slope by $-2sT_0$, its value differs by at most $10s^2$, and the denominator shift is $-sDH_2'$. Finally $|\bar C-C_X|\le10^5(yw^2+s)s$ by the explicit curvature. These estimates give the last three terms of $F$ and leave ample room in the budget.
\end{itemize}

\newpage
At $y=y_0$ a displacement above the necessary ceiling would make $E$ positive. In fact after substitution of either boundary path the comparison expression becomes
\[
 [P(y_0)-P(y)]w^2+[F(y)-F(y_0)]w^3
 \ \pm 8DKw^4+O(100w^4).
\]
On this band $P''/2>.008$ and $|F'|<100$ by substitution. Completing the square bounds the gain from changing $y$ by $100^2w^4/.032$. Since $8DK>6\cdot10^6$, this proves both claims, using the same outer bands as Appendix I.

\subsection{Determination of the coefficient}
Use $\tau_1=mw,\ \tau_2=T+r_2w^2+vw^3$. Temporarily set $D=d+cw+ew^2$ and $q=\widehat q$. For $G_i(w,p)=H(\tau_i,p,w)$ with this tolerance and load, define
\[
 \alpha_i=[w^2b]G_i(w,p_i+b),\quad
 \beta_i=[wb^2]G_i(w,p_i+b),\quad
 n_i=-\alpha_i/(2\beta_i).
\]
These are coefficients of a two-variable Taylor expansion. Both $\beta_i$ are positive by Appendix H. The quadratic in the displacement $p=p_i+nw$ contributes $\alpha_i n+\beta_i n^2$ at order three. Its minimizing shift is $n_i$. Write
\[
 h_i^0=-\frac{[w^3]G_i(w,p_i+n_iw)+C_{-,i}-C_{+,i}}
 {(1-d(1+t_i))^2J_i},\qquad
 \zeta_c=\frac{h_2^0-h_1^0}{1/J_1-1/J_2},\quad h=h_1^0+\zeta_c/J_1 .
\]
Indeed a cubic change of tolerance and load adds $(1-d(1+t_i))^2(J_i h-\zeta_c)$ to the cubic width coefficient. The two corrected gaps now vanish through degree three at the shifted samples. The interval evaluation gives
\[
\begin{array}{c|rrrr}
 i&n_i&C_{-,i}&C_{+,i}&h_i^0\\\hline
 1&-1.377474&.090155&-2.055817&-.670344\\
 2&-.891103&.481602&-2.731417&-.812500
\end{array}
\]
to the indicated rounding, and $h\simeq-2.794207909$.

\paragraph{Uniform control of the finite corrections.}
For the remainder proof take the stated $q$ and the two tolerances $D_\pm$ with $\pm10^6w^4$. For the left row of Appendix I use $Z=l$, and on the right use $Z=p\in[.2,4]$, $l=1-pw$. Each partial derivative of the regularized width correction with respect to $Z,D,t,B,w$ is bounded by 1000 in the interval representation specified below, holding the Taylor remainder multipliers fixed.

\newpage
For clarity, the regularization uses the formula of Appendix I. On the right substitute $n_A(l-1)=w\sqrt{p^2+2Aw}$ and the rationalized jump. On the left substitute $j/s=A/[n_A(l+1)(n_A(l+1)+l+1)]$. For the background increments in the slope, value and second-order remainder use respectively
$2\sigma sl C$, $6\sigma sl+s^2l^2 C$ and $u^2 C/2$ in the quotient $(W+\sigma k)/s$, with separate $C=1+\delta s^2$, $|\delta|\le10^5$. Use $(\bar C-1)u/s=\delta s$ with the same bound. These inclusions follow from the curvature formula. At zero the multipliers disappear, so holding their values fixed on a comparison segment suffices. There is no need to differentiate unknown Taylor remainders. The script checks the partials on 128 cells in each $Z$ interval with the full boxes of Appendix G.

Write $\delta_t=|t-t_i|$. At the left minimizing test and right shifted sample the correction errors are each bounded by
$10^5(w+\delta_t)$. Indeed $|D-d|<w$, the left minimizing location has derivative in $t$ bounded by 2 on the two boxes, and
\[
 |B-L(d,t_i)|\le 30(w+\delta_t).
\]
For the upper bound on $B$ use the left test. For the lower bound use the right sample, where $1-j<2w$, $|l-1|<w$ and $|q-Q|<2w$. Inserting these into the lower width with $|k-dt_i|\le .13w+.081\delta_t$ gives the stated bound. Trial widths satisfy it directly. For a trial at any left $l$ in the row add $1000|l-l_{\min}(t)|$ to the correction allowance. On the right the zero-spacing correction is independent of $p$, so the same allowance works throughout the $p$ interval.

\subsection{The two sides of the error enclosure}
For the lower tolerance use $t_*=\tau_1$ or $\tau_2+Kw^4$, and for the upper use $\tau_1$ or $\tau_2-Kw^4$. Put $p_*=p_i+n_iw$ and define
\[
 \mathcal G=H(t_*,p_*,w)+(C_{-,i}-C_{+,i})s
\]
at the current tolerance and load. The fourth Taylor coefficient evaluated over the base interval $[0,10^{-9}]$ is less than $-4\cdot10^6$ for the lower paths and greater than $4\cdot10^6$ for the upper paths. These signs bound $\mathcal G/w^4$ by the exact cancellations above.

\paragraph{Lower tolerance.}
Feasibility requires the corrected difference at the sampled controls to be nonnegative. The correction uncertainty is at most $6\cdot10^5w^4+2\cdot10^5s|t-t_*|$ since $|t_*-t_i|<2w$. In part 1 the $t$ derivative of $H$ at the path is bounded by $100w^2$ (the linear term cancels by the choice of $m$), and $H_{tt}/2<-.037$ on the box. The total possible gain beyond the constant allowance is at most $101^2w^4/.148$. In part 2 $H_t>.003$ and $t\le t_*$, so even the linear uncertainty cannot improve the bound. Both parts are infeasible.

\newpage
\paragraph{Upper tolerance.}
Take $t=t_*$ and
\[
 B=L(D_+,t)+C_{-,i}s-10^6w^4 .
\]
This changes $L$ by less than $2s$ and is interior to the corresponding part. On the left, writing $a_l=|l-l_{\min}(t)|$, the displacement costs at most $1000s a_l-.078a_l^2$ in the unfavorable direction after using the width curvature. Its maximum is below $4\cdot10^6s^2$, absorbed together with the constant allowance $3\cdot10^5w^4$ by the width reduction. The rest of the left row and the exterior comparisons were covered above or have fixed slack as in Appendix I.

For $.5\le p\le.8$ the right comparison uses
\[
 |H_p(t_*,p_*,w)|\le 10w^3,\qquad H_{pp}(t_*,p,w)/2\ge .4w.
\]
The first bound follows from vanishing through degree two by the definition of $n_i$ and the interval third coefficient. The second follows by integrating the mixed derivative as in Appendix I. Hence varying $p$ reduces the gap by at most $100w^5/1.6$. The margin $4\cdot10^6w^4$ covers this, the width reduction and the right correction allowance. The other bands in Appendix I apply unchanged: the quadratic coefficient outside $[.5,.8]$ in $[.2,4]$ is above $-10^5$, the full-jump excess at 1 is at most $.8w$, and $8k-D<8\cdot10^{-14}$. These estimates are rechecked for the new paths. This proves feasibility.

We have proved $D_-<U_i(q)\le D_+$ for both parts, so $|\Delta(q)|\le2\cdot10^6w^4$. The secant lower bound $.008$ proves Theorem~\ref{cubic}. In particular the coefficient is the limit of $(q_c-\widehat q)/s$ since $w^4/s=w\to0$. \hfill$\square$

\paragraph{Reproduction.}
The script \texttt{cubic.py} uses 512-bit balls and series through degree four. For the third coefficient of the $p$ derivative, let $O(k)$ be the odd part in $k$ of the fourth coefficient when the path increment in $w$ is $x$ and one adds $kx$ to the shifted $p$. Then $(8O(1)-O(2))/6$ extracts the linear term in $k$. The script also evaluates the original inverse control and fitted residual at the five trial contacts at each of $s=10^{-27},10^{-36}$. The largest absolute residual divided by $w^4$ is below 996 in those tests. These ten evaluations are independent checks of the contact formulas, separate from the uniform estimates.

\newpage
\section{A fourth coefficient that changes sign}\label{app:fourth}
The first three coefficients in Appendix J alternate. We ask whether the next sign is determined by those coefficients and the sensitivities. It is not. We give a family with exactly the same first three corrections, a fourth coefficient of either sign and an explicit transition between them.

Keep the interval, candidate rectangle and scaling of Appendix F. Write $u=X-\xi$, $b_0=1/200$, and let $F_a$ be the background of Appendix F. Define
\begin{align*}
 F_b(X)&=1-8b_0^2+6u+\sqrt{8}\,b_0
   \sum_{\epsilon=\pm1}\sqrt{(u+\epsilon b_0)^2+b_0^2},\\
 F_\mu(X)&=(1-\mu)F_a(X)+\mu F_b(X),\qquad 0\le\mu\le1.
\end{align*}
Both endpoints are sums of Euclidean block norms, including a positive affine block. At $\xi$ the value, first derivative and second derivative are $1,6,2$, respectively, and the third derivative vanishes. Put
\[
 F_\mu''(\xi+u)/2=1+\nu u^2+O(u^4),\qquad \nu=-15000+60000\mu .
\]
Indeed the single block gives $-3/(2\tau^2)$ with $\tau=.01$ and the symmetric pair gives $9/(8b_0^2)$. The common-window checks below give $r=4$, $g=G=8$ throughout.

\begin{theorem}\label{fourth}
For each fixed $\mu$, the coexistence load near $Q$ is real analytic in $w=s^{1/3}$ at zero by extension from positive $w$. It satisfies
\[
 q_c=Q+\theta_c w+\eta_c w^2+\zeta_c w^3+\chi(\mu)w^4+O(w^5)
\]
with the same coefficients through order three as in Appendix J. The fourth coefficient is affine in $\mu$, with
\begin{align*}
 113.19899153749&<\chi(0)<113.19899153750,\\
 -310.91268927816&<\chi(1)<-310.91268927815 .
\end{align*}
Its only zero lies in $(.26690845043,.26690845044)$. The fourth sign is positive below that zero and negative above it.
\end{theorem}
This result is local. No numerical range for the fifth-order remainder is asserted. In particular the explicit estimates of Appendices G--J were proved for $\mu=0$.

\newpage
\subsection{Analytic reduction of the active tests}
We justify the use of Taylor coefficients of optimized quantities. Use the exact residual $E$ of Appendix G with general $D,t,q$ near $d,t_i,Q$ and $k=Dt$. The control is parametrized by its target position. For a left upper test near $l_{\min}(t)$ solve $E=0$ for $B$. This equation is analytic after removing the common factor $s$ in the original residual. Its width derivative at zero is $-1/z^2$. The resulting width function has a strict nondegenerate minimum in $l$ at zero separation, by the curvature formula of Appendix G. Hence its minimum $B_L$ and minimizing position are analytic in $(D,t,q,w)$. The position is $l_{\min}(t)+O(w^3)$ and $B_L=L(D,t)+O(w^3)$.

At a right lower test $l=1-pw$ near $p_i$, put $B=B_L$ and take the gap $-z^2E$. The weak norm in scaled units is $w\sqrt{p^2+2Aw}$ for $w>0$, giving an analytic extension at zero. The leading gap is
\[
 H_0(D,t,q)=L(D,t)-(1-D(1+t))^2(A+q+8Dt-D).
\]
Subtract it and divide by $w$. The resulting function is analytic and has a nondegenerate minimum in $p$ at the base point $p_i$ by the factorization in Appendix H. Its minimizer and the unscaled minimum gap $M(D,t,q,w)$ are analytic. The minimum here suffices for all tests near the break. The proof in Appendix C bounds the loss from below by a positive constant times $1-l+s/((1-l)^2+s)$ on the inner side, uniformly near the tie. The other side loses at least half the jump. Thus competing $p$ stay in a compact subset of $(0,\infty)$ and must tend to the unique minimum of the first coefficient. The $O(s)$ residual change does not affect that localization.

Increasing $B$ to $B_L$ helps the right lower comparisons: for $z>0$ their exact derivative in $B$ is $-z/n_B(z)^3-\lambda s/n_B(z)<0$. Consequently elimination of width is exact near the optimizing contacts. For part 1 these are all the active tests. Maximizing $M$ in $t$ gives an analytic interior branch since $(H_0)_{tt}<0$ there. For part 2, $(H_0)_t>0$, and the exterior restriction below sets the largest admissible $t$. The remaining tests have strict limiting slack by the classification of Appendices C--E. In using this localization, one can take any sequence with $(D,t,q,B)\to(d,t_i,Q,L(d,t_i))$. Any unaccounted violation would have to limit to an active contact. For optimizing sequences, convergence to these two neighborhoods follows from Appendix B.

\newpage
\paragraph{Exterior restriction in part 2.}
For $l=y/w$ on the right write $t=T+w^2R$. With $B=B_L$ the exterior lower residual divided by $w^2$ is analytic for $y$ near $y_0$ and bounded $R$. Indeed the physical distances are $w^2$ times positive analytic units, the squared widths are proportional to $w^9$, and the order-zero term of the normalized residual is $8Dt-D$. The limiting quotient is
\[
 8DR-62DTy-\{L(D,T)-A\}/y^2.
\]
At the base point the maximum in $y$ is nondegenerate, and the derivative in $R$ is $8d>0$. The implicit function theorem applied to value zero and stationarity therefore gives an analytic ceiling $T+w^2R(D,q,w)$ and an analytic active $y$.

To see that this is the relevant ceiling, the fixed test $y_0$ bounds $t-T$ from above by $O(w^2)$ near $T$ since its $t$ derivative tends to $8d$. At the proposed ceiling, any competing exterior sequence must approach the right endpoint of the plateau, because the exterior sensitivity is strictly smaller elsewhere. For $l\to\infty$, $x=sl\to0$, the residual at that ceiling is
\[
 8D(t-T)-62k x-(B_L-A)/l^2+o(x+l^{-2}).
\]
This follows from Appendix G by expanding the sensitivity at zero; $s=o(x)$, $C_X-1=O(x^2)$ and $qj=O(s/l^2)$. Thus $y$ can neither vanish nor diverge on a competing sequence. On compact positive $y$ intervals the leading quotient has a unique maximum. This proves sufficiency, while the test at the active $y$ excludes any larger nearby $t$ by its positive $t$ derivative. The argument uses the width monotonicity already established.

On either branch the reduced gap at zero has derivatives $W_i^2J_i$ in $D$ and $-W_i^2$ in $q$, where $W_i=1-d(1+t_i)$. For the interior branch the $t$ derivative vanishes, and for the exterior branch the ceiling is constant at $w=0$. The two gap equations have nonsingular Jacobian since $J_2>J_1$. They give analytic common tolerance and load. Each branch gap increases with $D$ locally, so these equations represent simultaneous minimum errors. Appendix E identifies this crossing with $q_c$.

\paragraph{Dependence on the background.}
Near the finite contacts, changing $\nu$ changes the background slope by $O(s^3)$ and hence $E$ by $O(s^2)$. At the exterior contact the first change is in $\bar C u$ of Appendix G, equal to $-d\,\Delta\nu\,y_0^2w^4$ to fourth order. The sensitivity numerator changes only at order $w^6$. This proves invariance of the first three coefficients and isolates the fourth-order contribution.

\newpage
\subsection{Extracting the fourth coefficient}
Use the tolerance and load through degree three in Appendix J with no fourth terms initially. Let $[4]$ denote the coefficient of $w^4$. For the exterior residual set $t=T+r_2w^2+vw^3$, $y=y_0+\beta w$. Then
\[
 t_4=-\frac1{8d}\max_\beta [4]E .
\]
The quadratic in $\beta$ has leading coefficient $-P''(y_0)/2$. Higher shifts in $y$ do not enter by stationarity. In the first part take $t=mw+\alpha w^2$, and in the second add $t_4w^4$ to the exterior path. Put $B=L(D,t)+C_{-,i}w^3$. At $l=l_{\min}(t)$ on the left and $l=1-w(p_i+n_iw)$ on the right form
\[
 V=[4](z_-^2 E_- - z_+^2 E_+).
\]
The unknown fourth width adjustment cancels because both width derivatives of $z^2E$ equal $-1$ at zero. The omitted shifts of the left position cost $O(w^6)$ by stationarity. The right minimizing $p$ differs from the given path by $O(w^2)$ and the curvature is $O(w)$, hence the loss is $O(w^5)$. In part 1 the leading stationary displacement is $mw$ so the fourth coefficient is a strictly concave quadratic in $\alpha$, with quadratic term $(H_0)_{tt}/2$. Write $V_1$ for its maximum and $V_2$ for the second path value. Solving the two linear equations gives
\[
 a_i=-V_i/(W_i^2J_i),\qquad
 \chi=(a_2-a_1)/(1/J_1-1/J_2).
\]
In particular $dt_4/d\nu=y_0^2/8$ and
\[
 \frac{d\chi}{d\nu}=
 -\frac{(H_0)_t(d,T,Q)y_0^2}{8W_2^2J_2(1/J_1-1/J_2)}
 \simeq-.007068528013594 .
\]
All factors are independent of $\nu$ and the displayed sign is strict. This proves affinity. The interval calculations below complete Theorem~\ref{fourth}. \hfill$\square$

\paragraph{Checks and interpretation.}
The file \texttt{quartic.py} evaluates the original residual numerator through degree seven with 512-bit balls, checking the lower cancellations. It recovers the two quadratic maxima by evaluation at $0,1,-1$ and checks their vertices. The endpoint calculations agree with the slope formula. On 128 cells per side of $|u|\le10^{-5}$ interval hulls of the background derivatives verify left sensitivity below 5 and strictly decreasing right sensitivity. The two outer residual signs hold by linearity in the mixture and persist for small perturbations. Twenty additional evaluations in the original control coordinate give absolute trial residuals below $984w^5$ at $s=10^{-27},10^{-36}$. These are pointwise diagnostics. The sign reversal is an asymptotic statement. Even with the same three earlier signs, alternation at the fourth term depends on the background.
\newpage
\section{Fifth order and motion of the zero}\label{app:fifth}
Keep the mixture of Appendix K. We distinguish the zero of a coefficient from the mixture at which a truncated prediction is exact. Write
\[
 q_3(w)=Q+\theta_cw+\eta_cw^2+\zeta_cw^3,\qquad
 \mu_*=\frac{\chi(0)}{\chi(0)-\chi(1)},\quad w=s^{1/3}.
\]
We call a prediction low if it is strictly below the actual coexistence load.

\begin{theorem}\label{fifth}
For the family in Appendix K,
\[
 q_c(w,\mu)=q_3(w)+\chi(\mu)w^4+\psi(\mu)w^5+O(w^6).
\]
The fifth coefficient is affine in $\mu$. It has a single zero $\mu_5$ and satisfies
\[
 .24964567665<\mu_5<.24964567666,\qquad
 96.90531703262<\psi(\mu_*)<96.90531703263 .
\]
For every sufficiently small $w>0$, there is exactly one mixture $\mu_b(w)$ in $[0,1]$ at which $q_c(w,\mu)=q_3(w)$. This boundary extends analytically to zero and
\[
 \mu_b(w)=\mu_*+\lambda_b w+O(w^2),\qquad
 .22849009215<\lambda_b<.22849009216 .
\]
The cubic prediction is low below this boundary and high above it.
\end{theorem}

At the fixed mixture $\mu_*\simeq.266908450434$, the fourth term vanishes and the first error of the cubic prediction is positive, of order $s^{5/3}$. In particular the boundary moves towards a larger weight of the symmetric pair. The statement concerns this family and sufficiently small separations. It gives no numerical upper limit on $s$.

\paragraph{Joint analyticity.}
The analytic reduction in Appendix K admits $\mu$ as an additional parameter. The arguments of the regularized square roots stay positive locally, and the Jacobians there are nonsingular at every point of $\{0\}\times[0,1]$. The strict comparisons away from the contacts persist locally in $\mu$: otherwise a violating sequence with $\mu\to\mu_0$ would give an unaccounted contact for $\mu_0$ by the same compactness argument. The two shrinking regions use the positive break loss and strictly negative exterior sensitivity derivative of Appendix K, both bounded away from zero near each $\mu_0$. Thus the local analytic solutions represent the same unique crossing on overlaps. A finite cover gives a common neighborhood in $w$ and uniform Taylor remainders, also after one mixture derivative. At the endpoints one uses analytic extension of the local equations only.

\newpage
\subsection{One more order in the two width tests}
Use the common tolerance and load through degree four from Appendix K. In particular the coefficient of $w^4$ in $D$ is $a_1+\chi/J_1$. Write $[j]$ for extraction of the $w^j$ coefficient. The following identities specify the calculation in \texttt{fifth.py} without a numerical optimization at small $w$.

\paragraph{Exterior test.}
Use $t=T+r_2w^2+vw^3+t_4w^4$ and $y=y_0+\beta w$ with the maximizing $\beta$ from Appendix K. Then
\[
 t_5=-[5]E/(8d).
\]
Here the right exterior residual is evaluated before adding $t_5w^5$ to $t$. Its leading $t$ derivative is $8d$. An additional $O(w^2)$ shift in $y$ costs only $O(w^6)$ by stationarity and the $O(w^2)$ curvature. The width $B=L(D,t)+C_{-,2}w^3$ suffices, since the error in width is $O(w^4)$ and the exterior width derivative is $O(w^2)$. In the finite tests below add $t_5w^5$ to this second path. For the first path keep $t=mw+\alpha w^2$; its omitted displacement is $O(w^3)$ and costs $O(w^6)$ at a stationary maximum with bounded curvature.

\paragraph{Finite tests.}
For part $i$ use $B=L(D,t)+C_{-,i}w^3$ and $l=l_{\min}(t)$ on the left. On the right put
\[
 p=p_i+n_iw+bw^2,\qquad l=1-pw,\qquad
 V_i(b)=[5]\left(z_-^2E_--z_+^2E_+\right).
\]
The first derivative of each weighted test in $B$ is $-1+O(w^3)$ by the exact derivative formula in Appendix K. Hence the $O(w^4)$ width error contributes $O(w^7)$ to the difference. The left position error costs $O(w^6)$. On the right the omitted $O(w^3)$ displacement beyond the minimizing path costs $O(w^7)$ because the curvature is $O(w)$.

By the linear coefficient in Appendix H, $V_i$ is quadratic with positive leading coefficient $3AQW_i^2/(2p_i^4)$. The term linear in $b$ uses the $p$ derivative on the shifted path, whose first possible term is of degree three. This follows from the optimal choice of $n_i$ in Appendix J. Thus, with $g=1/J_1-1/J_2$,
\[
 a_i^{(5)}=-\frac{\min_b V_i(b)}{W_i^2J_i},\qquad
 \psi=\frac{a_2^{(5)}-a_1^{(5)}}{g}.
\]
Indeed the fifth tolerance and load coefficients enter the dual difference with multipliers $W_i^2J_i$ and $-W_i^2$, respectively. This is the same two-equation elimination as at fourth order.

\newpage
\subsection{Why the fifth coefficient is affine}
The optimizing $\alpha,\beta$ of Appendix K are independent of the mixture: the only direct fourth-order background contribution is the exterior term $-d\nu y_0^2$, independent of either displacement. Hence $t_4,\chi$ and the fourth tolerance coefficient are affine. At the exterior test a background change enters the normalized residual first at degree four. Through degree five this change is linear in $\nu$: the change in $F_\mu''/2$ is proportional to $u^2$ up to $O(u^4)$ with $u=O(w^2)$, and the change in the normalized sensitivity numerator starts at degree six. The substitution $y=y_0+\beta w$ preserves affinity. Products of two mixture-dependent path changes of order four cannot contribute at degree five. It follows that $t_5$ is affine as well.

In the finite tests direct background changes start at degree six. The fourth and fifth path coefficients therefore enter $V_i$ affinely; their products with a $bw^2$ shift have degree at least six. The quadratic and linear coefficients in $b$ are independent of $\mu$. Minimization thus preserves affinity. The interval checks yield
\[
\begin{array}{c|rrr}
 \mu & a_1^{(5)} & a_2^{(5)} & \psi\\\hline
 0&-25.630710&-41.263939&-1401.396656\\
 \mu_*&1.055388&2.136412&96.905317\\
 1&74.351505&121.339947&4212.146005
\end{array}
\]
to the indicated precision. Therefore $\mu_5=-\psi(0)/(\psi(1)-\psi(0))$ is strictly smaller than $\mu_*$.

\paragraph{The boundary.}
Divide $q_c-q_3$ by $w^4$ and extend analytically to zero. The resulting function is $\chi(\mu)+w\psi(\mu)+O(w^2)$. Its mixture derivative at zero is the negative constant $\chi(1)-\chi(0)$. The uniform derivative estimate and the opposite endpoint signs give existence and uniqueness over the full mixture interval for small $w$. The implicit function theorem gives
\[
 \lambda_b=\frac{\psi(\mu_*)}{\chi(0)-\chi(1)} .
\]
This proves Theorem~\ref{fifth}. \hfill$\square$

\paragraph{Reproduction.}
The script uses 512-bit intervals and the original residual numerator through degree eight. It checks lower cancellations, the quadratic curvatures and the affine interpolation at $\mu_*$. Substitution of $\mu=\mu_*+\lambda_b w$ directly in the background cancels the fifth load coefficient. Changing this speed by $-.01$ and $+.01$ gives coefficients near $+4.241117$ and $-4.241117$. At both the fixed and linearly shifted mixtures the original control equations were also evaluated at five trial contacts for $s=10^{-27},10^{-36}$. The twenty absolute residuals divided by $w^6$ were below 860. These trials do not bound the sixth-order remainder over an interval.
\newpage
\section{Sixth order and the first nonlinear dependence}\label{app:sixth}
Keep the family of Appendix K and write $w=s^{1/3}$. Put
\[
 q_4=q_3+\chi(\mu)w^4,\qquad q_5=q_4+\psi(\mu)w^5.
\]
The coefficient at the next order is positive even at its minimum. Its curvature comes entirely from optimizing the position of the exterior contact.

\begin{theorem}\label{sixth}
Uniformly for $0\le\mu\le1$ and sufficiently small positive $w$,
\[
 q_c(w,\mu)=q_5(w,\mu)+\rho_6(\mu)w^6+O(w^7),
 \qquad \rho_6(\mu)=C_2(\mu-\mu_v)^2+M_6 ,
\]
where
\begin{align*}
 1996299.1586&<C_2<1996299.1587,\\
 .24909749427&<\mu_v<.24909749428,\qquad
 102.76853<M_6<102.76854 .
\end{align*}
In particular $q_5$ is low throughout this family for sufficiently small $w$. The boundary of Appendix L satisfies
\[
 \mu_b(w)=\mu_*+\lambda_b w+\kappa_b w^2+O(w^3),\qquad
 4.75981635380<\kappa_b<4.75981635381 .
\]
There is also a unique mixture at which $q_c=q_4$ for each sufficiently small $w>0$. It equals $\mu_5+\lambda_4w+O(w^2)$ with $-.019<\lambda_4<-.018$.
\end{theorem}

The two boundaries thus move in opposite directions. The minimum of the sixth coefficient is distinct from both limiting zeros:
\[
 \mu_v<\mu_5<\mu_* .
\]
Here $M_6$ bounds the leading coefficient of the error. The result does not specify the size of an interval on which the sign of that error is guaranteed.

\paragraph{Setup.}
Use joint analyticity from Appendix L. Take $D$ and $q$ through degree five at the common optimum, initially with no sixth terms. Write $[j]$ for the coefficient of $w^j$. Use $i=1,2$ in formulas and denote the two limiting centers by $t_i=0,T$. For each moving center $t$ set $k=Dt$ and $\ell=a[(1+t)/(1+4t)]^{1/3}$. We use $E_\pm$ for the right lower and left upper residuals, with the subscript giving the sign of the side. In particular $E_-$ is the left test.

\newpage
\subsection{Width elimination through order six}
Start at $B^0=L(D,t)+C_{-,i}w^3$ and take
\[
 B^1=B^0+w^4[4]\{(\ell+D+k)^2E_-(\ell;B^0)\}.
\]
The left weighted derivative is $-1+O(w^3)$, and the correction to the minimizing location costs $O(w^6)$ in value. Hence $B^1$ agrees with the exact upper width through order four. This extra coefficient matters on the exterior because the derivative with respect to width there has order $w^2$.

\paragraph{Exterior.}
Take $t=T+r_2w^2+vw^3+t_4w^4+t_5w^5$. At $y=y_0+\beta w+bw^2$ evaluate the right exterior residual with $B^1$. Set
\[
 t_6=-\frac{1}{8d}\max_b [6]E_+ .
\]
Indeed the curvature in $y$ has order $w^2$, so omitting the next stationary displacement of order $w^3$ costs $O(w^8)$. The remaining width error contributes $O(w^7)$. The derivative with respect to $t$ at zero is $8d$ and the sixth coefficients of $D,q$ give no direct term here, since $8Dt-D$ vanishes identically at $t=T$. Add $t_6w^6$ to the second path.

\paragraph{Finite contacts.}
For part 1 take $t=mw+\alpha w^2+hw^3$. For either part recompute $B^1$ at the chosen $t$. In the left test take $l=\ell+jw^3$, and in the right test take $p=p_i+n_iw+b_iw^2$ with the minimizing shift $b_i$ from Appendix L. Define
\[
 V_i=\min_j [6]\{z_-^2E_- -z_+^2E_+\},
\]
and maximize the resulting $V_1$ over $h$. The two weighted width derivatives differ by $O(w^3)$, so using $B^1$ changes the gap only by $O(w^8)$. In the left test the omitted displacement is $O(w^4)$ and the curvature is bounded. On the right, curvature of order $w$ makes the omitted $O(w^3)$ displacement cost $O(w^7)$. The omitted $O(w^4)$ shift of the first center costs $O(w^8)$. The extrema are quadratic and strict by the three nondegenerate curvatures of Appendices G and K.
With $g=1/J_1-1/J_2$, the common sixth correction is
\[
 a_i^{(6)}=-\frac{V_i}{W_i^2J_i},\qquad
 \rho_6=\frac{a_2^{(6)}-a_1^{(6)}}{g}.
\]
The signs follow by adding $W_i^2(J_i\,\delta D-\delta q)$ to the degree-six gap. This is the same pair of dual comparisons as at degree five.

\newpage
\subsection{Source and sign of the quadratic term}
In the exterior chart the leading residual after removing the center displacement is $-w^2P(y)$ with $P$ from Appendix I. At order four the background term is $-d\nu y^2$, where $\nu=-15000+60000\mu$. Thus at order six the part involving the variable $b$ is
\[
 -\tfrac12 P''(y_0)b^2+(L_0-2d y_0\cdot60000\mu)b
\]
for a constant $L_0$. To see that there is no other mixture-dependent linear term in $b$, the fourth coefficients of the path enter the order-four residual only through $8dt_4$, independent of $y$. The earlier path coefficients are fixed. The position $y_0+\beta w$ is independent of $\mu$.

Before this maximization, the sixth coefficient at fixed $b$ is affine in $\mu$. Indeed products of two path changes starting at degree four cannot enter. In the exterior chart the background slope changes by $O(w^6)$ and the background value by $O(w^8)$; the slope difference between the two test locations, after division by $s$, starts at degree four. Products of these changes in the quotient have degree above six. The curvature contribution is linear in $\nu$. In the finite tests the direct background change first appears at degree six, still linearly. Its value there uses only the limiting positions. Neither the $jw^3$ nor the $hw^3$ shift can multiply a term of degree four or higher at degree six. Their optimizing gains are therefore independent of the mixture.

Maximizing the displayed quadratic adds the square of its linear coefficient divided by $2P''(y_0)$. Its quadratic part enters $t_6$ with multiplier $-1/(8d)$ and then enters $V_2$ with multiplier $(H_0)_t(d,T,Q)$. Consequently
\[
 C_2=
 \frac{(H_0)_t(d,T,Q)\,(2d y_0\cdot60000)^2}
 {16d\,P''(y_0)\,W_2^2J_2g}>0 .
\]
The factor $P''(y_0)=6(B_2-A)/y_0^4$ is positive. This identifies why the first nonlinear term occurs at order six: a displacement of order $w^2$ is optimized against a curvature of order $w^2$. With the exterior position held at its earlier path this quadratic contribution would be absent.

\paragraph{Evaluating the minimum.}
Let $C_0=\rho_6(0)$ and $C_1=\rho_6(1)-C_0-C_2$. Then
\[
 \mu_v=-C_1/(2C_2),\qquad M_6=C_0-C_1^2/(4C_2).
\]
The interval calculation also evaluates the original sixth-order optimization at $\mu_v$ and $\mu_*$, independently of interpolation. It gives $\rho_6(\mu_*)\in(736.05483,736.05484)$. The positive minimum and the uniform remainder imply the stated sign.

\newpage
\subsection{Two prediction boundaries}
Divide $q_c-q_3$ by $w^4$ and insert $\mu_*+\lambda_bw+\kappa_bw^2$. Since $\chi$ is affine, the order-two equation is
\[
 \chi'\kappa_b+\psi'\lambda_b+\rho_6(\mu_*)=0,\qquad
 \kappa_b=\frac{\rho_6(\mu_*)+\lambda_b(\psi(1)-\psi(0))}
 {\chi(0)-\chi(1)} .
\]
The term involving $\psi'$ accounts for evaluating the fifth coefficient at a moving mixture. It is positive and exceeds the contribution from $\rho_6(\mu_*)$. In particular the linear drift alone underestimates $\mu_b$ for sufficiently small $w>0$.

For the quartic prediction, division of $q_c-q_4$ by $w^5$ gives $\psi(\mu)+w\rho_6(\mu)+O(w^2)$. Its derivative with respect to mixture is positive uniformly for small $w$, and the endpoint signs are opposite. Thus the unique zero extends analytically from $\mu_5$ and
\[
 \lambda_4=-\frac{\rho_6(\mu_5)}{\psi(1)-\psi(0)}
 \simeq-.018414116691 .
\]
Below this boundary $q_4$ is high and above it $q_4$ is low. This completes Theorem~\ref{sixth}. \hfill$\square$

\paragraph{Selected values.}
The entries below are rounded. Here $b$ denotes the coefficient of $w^2$ in the active exterior position, not the original fitted displacement.
\[
\begin{array}{c|r|r}
 \mu & b & \rho_6(\mu)\\\hline
 0 & 1075.934577 & 123972.256253\\
 \mu_* & -69.828479 & 736.054834\\
 1 & -3216.784721 & 1125725.178427
\end{array}
\]

\paragraph{Reproduction.}
The script \texttt{sixth.py} uses 512-bit intervals and the response numerator through degree nine. In addition to the two endpoint solves, it checks the exterior curvature and the change of the maximizing $b$ against the derivative formula. With $\mu=\mu_*+\lambda_bw$ substituted directly, the remaining sixth correction is approximately $2018.693714$. Including $\kappa_bw^2$ cancels it; offsets of $\pm.1$ in $\kappa_b$ give opposite signs. The script evaluates the original inverse control and fitted residual at five trial contacts for each of five choices (both endpoints, $\mu_v$, $\mu_*$ and the quadratic boundary path) at $s=10^{-27},10^{-36}$. All 50 absolute residuals divided by $w^7$ are below $2.8\cdot10^6$. These checks do not certify a uniform numerical seventh-order error constant.
\newpage
\section{Exact mixture degrees at every order}\label{app:law}
Write $q_c(w,\mu)=\sum_{j\ge0}q_j[\mu]w^j$ in the family of Appendix K, with square brackets to distinguish a coefficient from a truncated prediction. The first nonlinear coefficient in Appendix M begins a sequence of pairs. Both members of a pair have the same polynomial degree, but their leading signs follow different rules.

\begin{theorem}\label{law}
For every integer $n\ge1$, both $q_{2n+2}[\mu]$ and $q_{2n+3}[\mu]$ are polynomials of exact degree $n$ in $\mu$. The signs of their highest coefficients are
\[
\begin{array}{c|cc}
 &1\le n\le264& n\ge265\\\hline
 {}[\mu^n]q_{2n+2} &(-1)^n&(-1)^n\\
 {}[\mu^n]q_{2n+3} &(-1)^{n+1}&(-1)^n
\end{array}
\]
In particular the leading mixture coefficients at orders 531 and 533 are both positive.
\end{theorem}
The signs refer to coefficients of $\mu^n$, not to evaluations at a given mixture. All assertions here use the specific backgrounds of Appendix K.

\subsection{An independent analytic variable}
Introduce $z=\mu w^2$ and first regard $w,z$ as independent local variables. This is a substitution in the local contact equations, not a claim about physical backgrounds for $\mu$ outside $[0,1]$. We show that their analytic solution for the load has the form
\[
 \mathcal Q(w,z)=Q+\theta_cw+w^2\mathcal A(w,z).
\]
The key point is that no negative powers survive the substitution $\mu=z/w^2$.

Indeed $F_b-F_a=O(u^4)$ and $F_b'-F_a'=O(u^3)$ at $u=X-\xi=0$, with analytic factors. In the finite tests $u=O(w^3)$, so after division by $s=w^3$ the slope difference contributes at worst $zw^4$ times an analytic function. Value terms have higher order. The left minimizing width is analytic by its nondegenerate contact. On the right the leading width gap $H_0$ is unchanged and division of the remaining gap by $w$ is regular. Thus the finite maximization and minimization equations in Appendix K are analytic with the new variable. At fixed $D,t,q$ the reduced finite gap agrees with that at $z=0$ through degree three in $w$.

\newpage
\paragraph{Exterior scaling.}
At the exterior contact write $u=yw^2$, $t=T+w^2R$. In the exact residual the slope difference uses a segment of length $sD$. The background enters through its averaged curvature and a quotient with nonzero denominator. Its scaled curvature perturbation is $O(zw^2)$ while the change of the slope in the quotient is $O(zw^4)$. Thus division of the exterior residual by $w^2$ is regular. At $w=0,D=d$ its expression becomes
\[
 8dR-P_z(y),\qquad
 P_z(y)=a_e y+b_e/y^2+dLzy^2,\qquad
 a_e=62dT,\quad b_e=B_2-A,\quad L=60000.
\]
The stationary point $Y(z)$ is the analytic continuation from $Y(0)=y_0$, since $P_0''(y_0)>0$. Only this local branch is used. The active ceiling and the two load equations therefore remain analytic by the same invertible Jacobians as in Appendix K. The ceiling displacement starts at $w^2$, so neither the constant nor the linear term of the load depends on $z$. Substituting $z=\mu w^2$ recovers the original branch by local uniqueness. This proves the degree upper bound, and identifies the two leading coefficients of interest with $[z^n]\mathcal A(0,z)$ and $[z^n]\mathcal A_w(0,z)$.

\subsection{The first two generating functions}
Write the ceiling displacement along the solution as $w^2R(z)+w^3V(z)+O(w^4)$. Set
\[
 U=Y(z)/y_0,\quad \gamma=2dLy_0/a_e,\qquad
 U^3(1+\gamma zU)=1,\quad U(0)=1 .
\]
The stationarity identity $2b_e/Y^3=a_e+2dLzY$ gives
\[
 R=P_z(Y)/(8d)=r_1U+r_2'U^{-2},\qquad
 r_1=\frac{a_e y_0}{16d},\quad r_2'=\frac{2b_e}{8d y_0^2}=2r_1 .
\]
For the next order put $c=c_1$, $\dot B=3(a+df(T))^2f(T)c$. Up to an additive constant independent of $z$,
\[
 V=v_2 U^{-2}+v_3 U^{-3},\qquad
 v_2=\frac{\dot B-cb_e/d}{8d y_0^2},\qquad
 v_3=\frac{B_2(1+T)}{4y_0^3}-\frac{a_e}{16}.
\]
To verify the formula, the averaged curvature perturbation is
$Lz(y^2w^2-dyw^3)+O(w^4)$ by averaging the square along the segment. Thus the degree-three residual at $Y$ is, up to a constant,
\[
 8dV+8cR-62cTY-\dot B/Y^2-2B_2d(1+T)/Y^3
       +Lz(d^2Y-cY^2).
\]
The shift of $Y$ has zero first variation. Eliminating $R$ and $zY$ gives the expression above. In particular the averaging term proportional to $d^2Y$ contributes to the odd orders.

\newpage
\paragraph{Transfer through the dual gap equations.}
Let $M$ be the reduced finite gap of Appendix K. Along the base paths
\[
 D=d+cw,\quad q=Q+\theta_c w,\qquad t=mw\ \text{or}\ T
\]
write $A_i=M_D$, $B_i'=M_q$ and $C=M_t$ on the second path. Use the first two coefficients of
\[
 K(w)=\frac{A_1 C}{A_1 B_2'-A_2 B_1'}=K_0+K_1w+O(w^2).
\]
For these coefficients it suffices to differentiate, at $p=p_i$,
\[
 H_0+wW^2\left[2p\left(\frac{A+q+D(8t-1)}W-A\right)
                      +\frac{qA}{2p^2}\right],\qquad W=1-D(1+t).
\]
This is the first-order width expansion. Derivatives of the minimizing $p$ drop out by stationarity; along the path the change in $p$ contributes only at order two to the displayed first derivatives, since the leading gap is independent of $p$ and the first-order partials are multiplied by $w$.

Subtract the equations at $z=0$ from those at fixed $z$. The differences of tolerance, load and center are $O(w^2)$, so their quadratic products do not enter before degree four. The first center is stationary, and the second center difference equals $w^2\Delta R+w^3\Delta V+O(w^4)$, where $\Delta$ subtracts the value at zero. Solving the two linearized equations gives the load difference $-K(w)(w^2\Delta R+w^3\Delta V)+O(w^4)$. Hence, modulo constants in $z$,
\begin{align*}
 \mathcal A(0,z)&=-K_0(r_1U+2r_1U^{-2}),\\
 \mathcal A_w(0,z)&=-D_1U-D_2U^{-2}-D_3U^{-3},\\
 D_1&=K_1r_1,\quad D_2=2K_1r_1+K_0v_2,\quad D_3=K_0v_3 .
\end{align*}
Here $K_0>0$. The 512-bit enclosures in \texttt{degree.py} give
\[
 D_1\simeq-.407335325821,\qquad D_2\simeq-.827282973826,\qquad
 D_3\simeq .018213106537 .
\]
The sign tests below use the intervals, not these rounded values.

\newpage
\subsection{Nonvanishing and an odd-order transition}
Put $X=-\gamma z$, $u(X)=U(z)$ and $a_n(k)=[X^n]u^k$. Since $Xu=X(1-Xu)^{-1/3}$, Lagrange inversion \cite{gessel} yields
\[
 a_n(k)=\frac{k}{3n}\frac{(1+(n+k)/3)_{n-1}}{(n-1)!},
 \qquad n\ge1 ,
\]
where the rising factorial of length zero is one. Indeed one applies inversion to $(1-Xu)^{-k/3}$ as a function of $Xu$. Thus $a_n(1)>0$ and
\[
 a_n(-2)/a_n(1)=-(n+1)/(2n-1),\qquad
 R_n=-a_n(-3)/a_n(1)>0 .
\]
The even leading coefficient is $(-\gamma)^n a_n(1)3K_0r_1/(2n-1)$. The odd one is $-(-\gamma)^n a_n(1)G_n$, with
\[
 G_n=D_1-D_2\frac{n+1}{2n-1}-D_3R_n.
\]
To bound the small difference in this formula, use $R_1=3,R_2=1,R_3=27/35$ and
\[
 \frac{R_{n+3}}{R_n}=
 \frac{(n+4)(4n-3)(4n)(4n+3)(4n+6)}
 {n(4n+1)(4n+4)(4n+7)(4n+10)} .
\]
The script checks every index up to 999. It finds $G_n>0$ through 264 and $G_n<0$ from 265 through 999; in particular
\[
 6.70\cdot10^{-6}<G_{264}<6.71\cdot10^{-6},\qquad
 -2.02\cdot10^{-6}<G_{265}<-2.01\cdot10^{-6}.
\]
The denominator minus numerator of the ratio is $8n(144n^2+308n+143)$. Thus the ratio is above $1-5/n^2$ for $n\ge997$. Each of the last three checked ratios $R_n$ exceeds $.473$. On each residue class the product of later factors is bounded below by
\[
 1-5\sum_{j\ge0}(997+3j)^{-2}
 \ge1-5(997^{-2}+1/(3\cdot997)).
\]
Consequently $R_n>.47$ for all $n\ge1000$. Since $D_2<0<D_3$,
$G_n\le D_1-D_2(1001/1999)-.47D_3<0$ there. Both leading coefficients are nonzero in every pair, proving Theorem~\ref{law}. \hfill$\square$

\newpage
\subsection{Seventh and eighth orders from the contact equations}
As a separate calculation, \texttt{high.py} extracts the full polynomials by solving the original response equations to degree eight at $\mu=0,1/3,2/3,1$. It uses the degree bound for interpolation, and checks the result at the additional point $\mu_*$. The leading terms agree with both generating functions. In ascending powers of $\mu$, rounded coefficients are
\[
\begin{array}{c|rr}
 &q_7&q_8\\\hline
 1 & -1671483.7451 & 348872356.9854\\
 \mu &13362023.6732 &-4165571993.0803\\
 \mu^2 &-26702456.0378 &16561690394.7620\\
 \mu^3 &0 &-21925413813.6661
\end{array}
\]
The following integers $j$ specify disjoint sign-changing intervals
$(j/10^{11},(j+1)/10^{11})$ using the unrounded coefficient enclosures:
\[
\begin{array}{c|rrr}
 q_7&24808435252&25231994190&\\
 q_8&23854950275&24990166828&26691383760
\end{array}
\]
The number of intervals equals the degree in each case. Thus all roots are simple and lie in the physical mixture interval. In particular the seventh correction is positive only between its two roots.

\paragraph{Details of the check.}
Start from Appendix M. For a chosen left position update $B$ twice by adding $z_-^2E_-$. Its derivative as a fixed-point iteration is $O(w^3)$, so the initial $O(w^4)$ error becomes $O(w^{10})$. For the seventh term one extra coefficient is required in $p$ at degree three. For the eighth also vary the exterior $y$ at degree three, the left position relative to its leading minimum at degree four, and the interior center at degree four. Each step optimizes a strict quadratic in the new displacement. Indeed the respective curvatures have orders $1,2,0,0$ in $w$ for $p,y,l,t$ (the first denotes a factor $w$). Stationarity makes omitted displacements cost at least degree nine. The mixed $p,t$ derivative is $O(w)$, so the fourth center displacement does not change the optimal third displacement of $p$. Width changes from moving the left position at degree four affect the exterior only beyond degree eight. At each order the same two gap multipliers determine the common tolerance and load. The script checks vanishing of all optimized gap coefficients through degree eight.

The all-order result concerns the analytic Taylor expansion at zero. It does not supply a new finite-separation error bound or a degree law for arbitrary backgrounds outside Appendix K.
\newpage
\section{Which background derivatives set the degree?}\label{app:weights}
We now vary the first derivative order at which two backgrounds differ. The argument also gives the first two occurrences of every mixed monomial for several independent variations. We keep the limiting tie and sensitivities of Appendix K. Thus the result covers many analytic backgrounds but uses a particular nondegenerate dual contact configuration.

\paragraph{Hypotheses.}
Use $u=X-\xi$, and consider a finite affine family
$F=F_*+\sum_i\mu_i H_i$ of real analytic backgrounds near the observation window. The common value and first three derivatives at the center are $1,6,2,0$. Retain the positivity, compactness and interior hypotheses of Appendix A. Assume the sharp left sensitivity is strictly below 8, and the right one strictly below 8 off the endpoint, with a window as in Appendix K or shortened on the exterior sides. The endpoint derivative is then $-62$. Work locally in parameter space, with these hypotheses stable in a neighborhood. Let
\[
 H_i''(\xi+u)/2=L_i u^{p_i'+1}+O(u^{p_i'+2}),
 \qquad p_i'=m_i-3\ge1,\quad L_i\ne0 .
\]
Here $m_i$ is the first nonzero derivative order of $H_i$. Primes on $p_i'$ distinguish these integer weights from the two contact positions of Appendix H.

\begin{theorem}\label{weights}
For a nonzero multi-index $\alpha$ set $n=|\alpha|$ and $P=\sum_i p_i'\alpha_i$. In the expansion of the load in $w=s^{1/3}$ the monomial $\prod_i \mu_i^{\alpha_i}$ is absent before order $2+2P$. It has nonzero coefficients at both orders $2+2P$ and $3+2P$. The sign at its first occurrence is
\[
 (-1)^n\prod_i\operatorname{sign}(L_i)^{\alpha_i}.
\]
In particular each load coefficient is a polynomial in the parameters. For a single variation of first derivative order $m\ge4$,
\[
 \deg_\mu q_j\le\left\lfloor\frac{j-2}{2(m-3)}\right\rfloor
 \quad(j\ge2).
\]
Equality holds at $j=2+2n(m-3)$ and $j=3+2n(m-3)$ for all $n\ge1$.
\end{theorem}
For $m=4$ the two progressions cover all orders from four on. For $m>4$ there are intermediate orders. We give a generic sharpness statement for those orders below.

\newpage
\subsection{Weighted contact equations}
Repeat the analytic reduction of Appendix K with independent variables $z_i=\mu_i w^{2p_i'}$. The rescaled equations are used only to extract Taylor coefficients. In a finite test, the change of slope divided by $s$ is of order
\[
 \mu_i w^{3(m_i-2)}=z_i w^{p_i'+3}.
\]
Value changes have higher order. Thus the finite gap is unchanged through degree three at fixed tolerance, load and center. In the exterior test, at $u=yw^2$, the curvature perturbation is of order $z_iw^2$, and the slope perturbation in the control quotient is of order $z_iw^4$. Taking the segment average before dividing the slope difference by $s$ avoids any singularity. In fact the averaged curvature correction through degree three is
\[
 \sum_i L_i z_i\left(y^{p_i'+1} w^2
 -\tfrac12(p_i'+1)d y^{p_i'} w^3\right).
\]
All these statements follow by substitution into convergent Taylor series. The analytic systems for the finite contacts, the exterior stationarity and the two active gap equations have the same nonsingular base Jacobians as in Appendix K. Thus the load is
\[
 \mathcal Q(w,\mathbf z)=Q+\theta_c w+w^2\mathcal A(w,\mathbf z).
\]
This proves the support bound. Only finitely many monomials are possible at each order because the weights are positive.

\paragraph{Leading exterior equation.}
Write $a_e=62dT$, $b_e=B_2-A$ as in Appendix N. With $Y$ the analytic stationary location continued from $y_0$, the first ceiling coefficient is
\[
 R=\frac{a_e Y+b_e/Y^2+d\sum_i L_i z_i Y^{p_i'+1}}{8d}.
\]
Set $U=Y/y_0$ and $X_i=-\gamma_i z_i$ with $\gamma_i=d(p_i'+1)L_i y_0^{p_i'}/a_e$. Stationarity gives
\[
 U^3\Big(1-\sum_i X_i U^{p_i'}\Big)=1,\quad U(\mathbf0)=1,\qquad
 \frac{8dR}{a_e y_0}
 =U+\tfrac12 U^{-2}-\sum_i\frac{X_i U^{p_i'+1}}{p_i'+1}.
\]
Here $\gamma_i$ are local scaling constants. At the next order the ceiling coefficient is again $V=v_2U^{-2}+v_3U^{-3}$ up to a parameter-independent constant, with $v_2,v_3$ from Appendix N. Indeed $8cR$ cancels the direct terms $c\sum L_i z_i Y^{p_i'+1}$, and the average correction uses
$d\sum(p_i'+1)L_i z_i Y^{p_i'}=2b_e/Y^3-a_e$. All remaining terms are those of Appendix N. In particular $K_0,K_1$ there are unchanged.

\newpage
\subsection{A mixed coefficient formula}
For $k=1,-2,-3$ put
\[
 A_\alpha(k)=[\mathbf X^\alpha]U^k
 =\frac{k}{3\alpha!}\left(1+\frac{P+k}{3}\right)_{n-1},
 \qquad \alpha!=\prod_i\alpha_i!.
\]
To derive this identity replace $\mathbf X$ by $t\mathbf X$ and set
$V_*=t\sum_i X_i(1-V_*)^{-p_i'/3}$. Then $U^k=(1-V_*)^{-k/3}$. Univariate Lagrange inversion in $t$ and the multinomial formula give the displayed expression. In particular $A_\alpha(1)>0$ and $A_\alpha(-3)<0$.

Let $R_\alpha=[\mathbf X^\alpha]R$. Differentiating the stationary value in $X_i$ leaves only the direct derivative, since the derivative with respect to $U$ vanishes. Thus for $\alpha_i>0$ one obtains
\[
 R_\alpha=-\frac{a_e y_0}{8d}
 \frac{[\mathbf X^{\alpha-e_i}]U^{p_i'+1}}{\alpha_i(p_i'+1)}
 =-\frac{a_e y_0}{8d}\frac{3A_\alpha(1)}{P+3n-2}.
\]
For $n=1$ use the constant coefficient one in the middle expression. Write $B_\alpha=\prod_i(-\gamma_i)^{\alpha_i}$. The two requested coefficients, divided by $B_\alpha$, are
\begin{align*}
 E_\alpha&=-K_0R_\alpha,\\
 O_\alpha&=-K_1R_\alpha-K_0\{v_2 A_\alpha(-2)+v_3 A_\alpha(-3)\}.
\end{align*}
These follow from the linearized dual gap elimination in Appendix N. Since $K_0>0$, the first is positive. Its sign after restoring $B_\alpha$ is as claimed. The second involves a possible cancellation. The next argument excludes it for all weights simultaneously.

\paragraph{A field separating the constant term.}
Use $F=f(T)$ and $\mathbb E=\mathbb Q(F,d)$ with the tie equations of Appendix F. The quantities $a_e,b_e,y_0^3,K_0,v_3$ lie in $\mathbb E$ and $v_3>0$ by Appendix N. Denote the two positive break locations of Appendix H by $p_1,p_2$. We claim
\[
 K_1\in\mathbb E p_1+\mathbb E p_2,\qquad
 v_2\in\mathbb E y_0p_1+\mathbb E y_0p_2.
\]
Indeed $p_i^3\in\mathbb E$, so $p_i^{-2}$ is an $\mathbb E$-multiple of $p_i$. The equal-gain equations express $c,\theta_c$ linearly in the two $p_i$. The first stationary displacement $m$ of Appendix I belongs to the same span by differentiation of the first-order gap at the interior optimum. These linear quantities and the terms proportional to $p_i,p_i^{-2}$ give the linear coefficient in the quotient defining $K$. Finally $v_2$ is an $\mathbb E$-multiple of $c/y_0^2$, as required.

\newpage
\subsection{Noncancellation by the field trace}
The two quantities $(y_0p_i)^3$ in $\mathbb E$ have absolute field norms with 2-adic valuations $-10$ and $8$, respectively. Here the valuation of a rational number counts factors of 2 in its numerator minus those in its denominator. We give the calculation to specify the field and the degree used in this test.

The cubic $f_*=F^3-972/512$ is irreducible over the rationals since $972/512$ is not a rational cube. Set $v_*=2-F$. The quadratic for $d$ is
\[
 P_*=v_*^3d^2+(81/64-3v_*^2)d+3v_*-9/4 .
\]
Its discriminant $-3(8F-19)(8F-7)^3/4096$ is not a square in $\mathbb Q(F)$. Indeed reduction modulo 5 at $F=1$ gives 3, a nonsquare. To justify reduction, express a prospective square root in the power basis and multiply by the smallest nonnegative power of 5 clearing its 5-denominators. If that power were positive, the reduced polynomial would square to zero modulo $f_*$ over $\mathbb F_5$. The cubic is square-free there, so all its reduced coordinates would vanish, contradicting minimality. Thus the field degree is six.

Compute the norms of
\[
 \frac{2((a+dF)^3-A)}{62dT}\,\frac{AQ}{2(Z_i^3-A)},
 \qquad Z_1^3=1,\quad Z_2^3=(1-9d/8)^{-1}.
\]
For a polynomial numerator or denominator $G(F,d)$ first form
$\operatorname{Res}_d(P_*,G)/(v_*^3)^{\deg_d G}$, then take the norm in $F$ by the monic cubic, and divide the two results. The rational calculation in \texttt{weights.py} gives the valuations above.

Neither valuation is divisible by three. Hence neither quantity is a cube in $\mathbb E$. The cubic minimal polynomial of each $y_0p_i$ has no quadratic term, so its trace is zero. This remains true in the compositum over $\mathbb E$ by transitivity. Now $R_\alpha$ is an $\mathbb E$-multiple of $y_0$. In $K_1R_\alpha$ and $v_2A_\alpha(-2)$ every summand is thus an $\mathbb E$-multiple of some $y_0p_i$. Taking normalized trace of $O_\alpha$ to $\mathbb E$ leaves exactly $-K_0v_3 A_\alpha(-3)$, which is nonzero since $A_\alpha(-3)=-(P/3)_{n-1}/\alpha!$ and $P>0$. This proves Theorem~\ref{weights}. \hfill$\square$

This trace test uses the algebraic data of the specified tie. The support argument and the nonzero first coefficient require only the analytic contact reduction with the indicated nonzero factors. The proof of a nonzero second coefficient does not extend automatically to arbitrary ties.

\newpage
\subsection{Intermediate orders and realizability}
Fix one weight $p=m-3$ and a direction $H$ as above. Add independent higher-order directions $H^{(h)}$ of weights $p+h$, $1\le h<p$, all in the same mixture:
\[
 F_*+\mu\Big(H+\sum_{h=1}^{p-1}b_hH^{(h)}\Big).
\]
For almost every vector of sufficiently small real $b_h$, the degree bound is attained simultaneously at every $j\ge 2+2p$. Indeed write $j=2+2np+2h+\epsilon$ with $n\ge1$, $0\le h<p$, $\epsilon=0,1$. For $h=0$ the theorem suffices. Otherwise the coefficient of $\mu^n$ is a polynomial in the $b_h$, with a nonzero coefficient of the monomial $b_h$ by applying the theorem to $\alpha=(n-1,1)$ for the two directions of weights $p,p+h$. Therefore its exceptional set has measure zero. Take the countable union over $j$. This statement concerns generic choices of the specified higher terms; it does not assume noncancellation at intermediate orders for every fixed background.

\paragraph{Finite block construction.}
The required directions can be realized together up to any prescribed finite derivative order. For a fixed width $\delta>0$, the derivatives through order $M$ at $u=0$ of translates of $\sqrt{u^2+\delta^2}$ span $\mathbb R^{M+1}$ as the translation varies. Otherwise a constant-coefficient linear differential operator would annihilate this function on an interval, hence on the real line by analyticity. Its solutions extend to entire functions by the matrix exponential, whereas an entire square root of $u^2+\delta^2$ is impossible because its zeros are simple. Select a finite spanning set and include the reflected translates. Provide all of them with small positive symmetric weights. Add a centered rounded block to bring the total second derivative to 2, then a positive affine block to set the value and slope to 1 and 6. The affine block is positive on $X\ge0$ for small widths and sufficiently small auxiliary weights since $1-6\xi>0$. The third derivative is zero by symmetry of the rounded part. Signed changes of the weights can now prescribe each desired first nonzero derivative while keeping the lower ones fixed. Rescale the directions to preserve positive weights. A common short exterior window works by the strict derivative at the right endpoint and the smaller left sensitivity.

\paragraph{Why the third derivative is different.}
If instead $F''/2=1+\lambda\mu u+O(u^2)$ with $\lambda\ne0$ and $62+8\lambda\mu>0$, the leading exterior loss already uses $a_e=(62+8\lambda\mu)dT$. Its minimum is proportional to $a_e^{2/3}$, with fixed $b_e>0$. Thus $q_2$ is a constant plus a nonzero multiple of $(62+8\lambda\mu)^{2/3}$ by dual elimination. The polynomial conclusion can fail at this boundary.

\newpage
\subsection{Checks and examples}
The first order of occurrence depends on the derivative order as follows. The last column gives the first two powers carrying the square of the parameter.
\[
\begin{array}{c|c|c|c}
 m & p=m-3 & \mu & \mu^2\\\hline
 4&1&4,5&6,7\\
 5&2&6,7&10,11\\
 6&3&8,9&14,15\\
 7&4&10,11&18,19
\end{array}
\]
For three formal directions with $(p_1',p_2',p_3')=(1,2,3)$ and $L_i=1$, the first two nonzero coefficients are as follows. The numbers are rounded; rescaling a direction multiplies each row by its corresponding monomial factor.
\[
\begin{array}{c|c|rr}
 \alpha &\text{orders}&\text{first}&\text{second}\\\hline
 (1,0,0)&4,5&-.007068528&.093559044\\
 (0,1,0)&6,7&-.006446383&.084272087\\
 (0,0,1)&8,9&-.005878996&.075895147\\
 (1,1,0)&8,9&.001517160&-.020045859\\
 (1,1,1)&14,15&-.001979839&.025549789
\end{array}
\]
For example the interaction of a fourth- and a fifth-derivative change enters at order eight, the same order as the linear response to a sixth-derivative change. Varying only one common parameter can therefore combine terms of different origins.

\paragraph{Reproduction.}
The file \texttt{weights.py} checks the discriminant and both rational norms, including the leading coefficient correction for a nonmonic quadratic. Independently of inversion, it solves the stationary polynomial equation by matching homogeneous terms successively. It compares $U,U^{-2},U^{-3}$ and the normalized stationary value with the formulas for every nonconstant monomial through total degree eight in three variables (164 multi-indices). Taking $p_1'=1$, $L_1=60000$ also recovers the leading coefficients at orders four through eight in Appendix N. These calculations verify exact identities and selected numerical coefficients; the all-order result follows from the preceding argument.
\newpage
\section{Relation to prior work and verification}\label{app:checks}
The dual norm calculation uses standard convex duality \cite{bv}. Observations of optimal solutions are central to inverse optimization \cite{ass}. Our observable is the maximizing dual ratio over a continuous window, with deterministic uniform error and a prescribed two-component perturbation. The Maxwell-set language in \cite{sk} motivates keeping track of global ties, but the moving endpoint requires a separate feasibility check. The fraction $1/3$ comes from two integrations of a linear displacement, and doubling follows from an ordinary quadratic expansion. The model-specific content is the identification of the active branches, the global sign certificate on the critical curve and the coefficients of the two admissibility thresholds.

\paragraph{Monotonicity on a finite interval.}
For the example one can avoid any unspecified smallness condition on $T$. Put $B_f=-f''$, $p=f'$, $m_1=(1+t)^{-1}$ and $n_1=r/(1+rt)$. On $|t|\le T$ one has $Y'=B_fY/[2(p+Y)]$, hence
\[
 \frac{Y''}{Y'}+\frac{B_f}{p+Y}
 <\frac{B_f'}{B_f}+\frac{5B_f}{2p}
 =-\frac{4m_1+5n_1}{3}
 +\frac{5(m_1-n_1)^2}{3(2m_1+n_1)}<0 .
\]
The last numerator after multiplication by $3(2m_1+n_1)$ is $-3m_1^2-24m_1n_1$. Since $D'=p+Y+(1+t)Y'$, the numerator of $d_f'$ is
$(p+Y)Y''+B_fY'-2(Y')^2<0$. Thus $E'=-Dd_f'>0$.
\paragraph{Additional checks.}
The file \texttt{bridge.py} checks the inverse inequalities' algebra, the unrestricted comparison, the background derivatives, the sensitivity limit and the finite examples in Appendix B. The compactness and convergence arguments are analytic.

\paragraph{Endpoint tests.}
The script \texttt{endpoints.py} uses the $G=16$ background in Appendix B, $A=1/8$, $Q=1$, $k=1/16$ and the exact scaling of Lemma~\ref{edge}. For $s=10^{-6},10^{-10}$ it checks six controls per sign for the target and three candidate regimes $B_s=0,s,1$, with $B_s=h\rho^2/(2\kappa s^3)$. It brackets the residual zeros directly, testing the one-sided derivatives at a sharp corner. At $\theta=0$ the normalized edge coefficient tends to $(1/20)^{1/3}$. The two signs at $s=10^{-15}$ give approximately $0.36840132$ and $0.36840159$. The script also tests both edges at $\theta=\pm1$. These finite trials are separate from the uniform proof.

\end{document}